\documentclass[11pt]{article}
\usepackage{qrs-paper}
\usepackage{longtable,booktabs,array,calc}
\usepackage{fancyvrb,xurl,mathrsfs}
\usepackage{tikz}

\DeclareUnicodeCharacter{03C7}{\ensuremath{\chi}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\allowdisplaybreaks[2]
\definecolor{accent}{RGB}{8,100,100}
\definecolor{light}{RGB}{230,244,243}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1}\enspace}
\newcommand{\diagram}[2]{\par\smallskip\noindent{\small\textbf{Figure #1.} #2\par}\smallskip}
\newcommand{\kicker}[1]{\par\noindent{\sffamily\small\bfseries\color{accent}#1}\par}
\newcommand{\partlink}[2]{\hyperlink{proof#1}{#2}}
\hypersetup{pdftitle={The chromatic number of random regular graphs at every sufficiently large fixed degree},pdfauthor={CHAN TIN PING},bookmarksopen=true,bookmarksnumbered=true}
\title{The chromatic number of random regular graphs\\at every sufficiently large fixed degree}
\author{CHAN TIN PING\thanks{CHAN TIN PING initiated the research programme and contributed to its conceptual framework, particularly the reformulation of random systems and the formulation of queries at appropriate levels of precision. ChatGPT and Codex (OpenAI) developed the mathematical arguments and proofs, performed computational checks, formalized the results in Lean~4, and drafted and revised the manuscript.}}
\date{}
\begin{document}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  {\LARGE\@title\par}\vskip .75em
  {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}\par}
\makeatother
\maketitle
\begin{abstract}
For every sufficiently large fixed degree \(d\), we determine a single integer equal with high probability to the chromatic number of a uniform simple \(d\)-regular graph, as the number \(n\) of vertices tends to infinity through \(nd\) even. Earlier bounds leave at most one degree undecided for each sufficiently large fixed palette size \(k\). We locate the candidate, exclude equality in a scalar fixed-point test and prove that a positive score gives a proper colouring. The negative implication follows from the interpolation bound of Ayre, Coja-Oghlan and Greenhill. We count warning assignments whose remaining list constraints form a forest, control pairs of assignments by a directional entropy estimate and condition on short cycles. The integer rule uses exact arithmetic. Both the colourability and chromatic-number statements have Lean~4 formalizations.
\end{abstract}
\kicker{WHY ONE INTEGER MATTERS}
Give every vertex exactly \(d\) neighbours and choose the graph uniformly from all simple labelled graphs with these degrees. How many colours are needed to give adjacent vertices different colours? A typical graph must have some minimum palette size, but different graphs of the same degree might require different numbers of colours.

For a fixed palette of \(k\) colours, the earlier upper and lower bounds on the transition differ by about \(0.386\) in degree~\cite{RGCEH}. This is less than one. If that interval contains an integer, however, those bounds alone do not determine the limiting probability of \(k\)-colourability at that degree. Even an increasingly accurate approximation can miss which side that integer is on.

\lead{Our decision rule.}
Locate a single candidate degree \(a(k)\). Below it \(k\) colours suffice with high probability, and above it they fail with high probability. At the candidate itself evaluate the sign of an expression at a specified root of a polynomial equation. The sign cannot be zero. This resolves the last case and gives one typical chromatic number at \emph{every} sufficiently large fixed degree. The theorem gives no numerical starting degree.

\lead{Why the positive sign is difficult.}
It says that the expected number of consistent local messages grows exponentially. There are two possible failures. The messages might never extend to a legal colouring, or a few rare graphs might account for almost the entire expectation. We select messages that can be extended, then compare two such assignments on the same random graph. Crucially, we must obtain a colouring at the candidate degree itself. Losing even one unit of degree could lose the entire conclusion.

\clearpage
\kicker{FROM LOCAL MESSAGES TO A PROPER COLOURING}
\lead{Which constraints still matter?}
A warning along an edge reports the unique colour left at its sender after omitting the recipient's message, or a wildcard if several choices remain. At each vertex delete the colours reported by its neighbours to obtain its list. Require every list to be nonempty. A vertex with just one choice is called hard. It sends that colour whenever removing the recipient's message still leaves just that colour.

Suppose a hard vertex must use red. If the hard vertex sends red, its neighbour removes red from its list. Otherwise the incoming message was the unique occurrence of another colour, say blue. The sender of blue then has the singleton list blue, since even with the recipient omitted it had only blue. Thus no choice at a neighbour creates a conflict with a hard vertex.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small},
 ch/.style={circle,draw=accent,fill=light,inner sep=2pt,minimum size=8mm,font=\bfseries}]
\foreach \x/\s/\v in {0/{1,2}/2,3/{2,3}/3,6/{1,3}/1,9/{4,5}/4}{
\node at (\x,.86) {\(\{\s\}\)};
\node[ch] (c\v) at (\x,0) {\v};}
\draw[very thick,accent] (c2)--(c3)--(c1);
\draw[dashed,gray,thick] (c1)--(c4);
\node[below,accent] at (3,-.45) {remaining constraints};
\node[below,gray] at (7.7,-.45) {disjoint lists};
\end{tikzpicture}
\end{center}
\diagram{1}{Lists are above the vertices. One possible choice appears inside each vertex. The dashed edge can never be monochromatic. The two solid edges form a tree.}
Keep only edges between vertices with several choices and intersecting lists. If these edges form a forest, choose a colour at each root and work outwards. Each child has at least two choices and only its parent to avoid. We count this sufficient class of assignments. A cycle need not prevent colouring, but the greedy guarantee no longer applies.

\lead{Why a second assignment helps.}
The second moment counts pairs of assignments on one pairing of the \(nd\) edge ends. Very similar pairs behave like one assignment. Intermediate overlaps lose entropy. The delicate case is near independence, where the loss tends to zero. We compare the information shared by two entire neighbourhoods with that shared at a single edge. At each end consider the two outgoing messages together. Call this pair hard when both are colours, soft when it includes a wildcard. On a hard--soft edge the two orientations share a likelihood ratio \(x\). We split it into factors \(f(x)\) and \(x/f(x)\), keeping the factor on the rare soft row close to one. The hard row absorbs most of the change while the product stays exact (Warning II, (6)).

\lead{From a positive chance to high probability.}
Short cycles cause persistent count fluctuations. Computing their effect, including cycles of remaining constraints, allows small-subgraph conditioning. Conditioning also on the absence of loops and multiple edges gives the uniform simple graph.
\clearpage
\section*{Where the boundary case enters}
Throughout the paper \(G_{n,d}\) denotes the uniform simple \(d\)-regular graph on \(n\) labelled vertices. Write \(\chi\) for its chromatic number. Limits take \(n\to\infty\) with \(nd\) even and \(k,d\) fixed. An event holds with high probability (whp) if its probability tends to one. Logarithms are natural.

For fixed \(d\), Achlioptas and Moore~\cite{RGAM} proved two-point concentration.
Kemkes, P\'erez-Gim\'enez and Wormald~\cite[Theorem~1]{RGKPW} identified an explicit pair and determined the value for a range of degrees.
For each sufficiently large fixed \(k\), Coja-Oghlan, Efthymiou and Hetterich (CEH)~\cite[Theorem~1.1 and Corollaries~1.2--1.3]{RGCEH} left at most one integer degree undecided in a window of width \(2\log 2-1+o_k(1)\).
In the notation of (1)--(3) below, the scalar recursion and its complexity already appear in the cavity calculation of Krzakala, Pagnani and Weigt~\cite[eqs.~(35), (49)]{RGKrz}, with their \((q,c,\eta)=(k,d,p)\).
See also Zdeborov\'a and Krzakala~\cite[eq.~(35)]{RGZK}.
Indeed, \((Z_{d-1}-Y_{d-1})/k\) is the probability that a specified colour is the sole missing colour.
At \(d=a(k)\), the sign in (3) is the sign of
\(\Sigma_{d,k}(\alpha)=\log Z_d(\alpha)-(d/2)\log(1-kp^2)\).
A negative value at this one point suffices for the interpolation bound of Ayre, Coja-Oghlan and Greenhill (ACG)~\cite[Theorem~1.1 and eqs.~(1.5), (1.8)]{RGACG}, since their criterion takes a minimum over \([0,1]\).
Here we locate the candidate degree, rule out equality and prove colourability for the positive sign at the selected root.

Our proof counts warnings that extend to colourings.
Related constructions include covers for \(G(n,m)\)~\cite{RGCO} and the treatment of free trees in regular NAE-SAT~\cite{RGSSZ,RGNSS}.
Here two vertices with several available colours create a residual edge only when they are adjacent and their lists intersect.
We track cycles of these edges separately in the small-subgraph conditioning argument~\cite{RGRW,RGJ,RGKPW,RGCEH}.

\lead{Reading the proof.}
Section 1 gives the decision rule and §2 proves it. Section 3 evaluates it with integers, and §4 explains the finite checks and the formal statements. The supplement separates the argument into three parts.

\begin{itemize}
\item \partlink{1}{Marked Pairings} computes the contribution of short cycles and the second-moment constant.
\item \partlink{2}{Warning I} proves that equality is impossible, restricts the count to extendible assignments and reduces the second moment to an information inequality.
\item \partlink{3}{Warning II} proves the inequality. Its final calculation specializes the two-word estimate to identical edge ends, avoiding any dependence on a random graph threshold in another model.
\end{itemize}

\lead{Formalization.}
The \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/proofs/regular/DotRegularActualFinal.lean}{Lean theorems} cover the uniform simple graph. The printed and formal proofs share the integer rule and use different routes to its probability estimates.

\clearpage
\section{The limiting integer rule}\label{the-limiting-integer-rule}

Put \(m=k-1\) and \[
 a(k)=\left\lceil\frac{2\log m}{\log(m^2/(m^2-m+1))}+\frac12\right\rceil .
 \tag{1}
\] At \(d=a(k)\), let an incoming warning be a wildcard with probability \(\alpha\) and each specified colour with probability \(p=(1-\alpha)/k\). When a vertex sends a warning to a neighbour, it leaves out the incoming warning from that neighbour. It sends the unique remaining colour if there is one, and a wildcard if there are several. In \(j\) independent inputs, \(Z_j\) and \(Y_j\) below are the probabilities that at least one and at least two colours remain. Requiring the outgoing wildcard probability, conditional on at least one remaining colour, to reproduce \(\alpha\) gives the scalar equation. Take its solution in \([2/(5m),3/(5m)]\): \[
 \alpha=\frac{Y_{d-1}(\alpha)}{Z_{d-1}(\alpha)},\qquad
 \begin{aligned}
 Z_j(\alpha)&=\sum_{i=1}^k(-1)^{i+1}\binom ki(1-ip)^j,\\
 Y_j(\alpha)&=\sum_{i=2}^k(-1)^i(i-1)\binom ki(1-ip)^j,
 \end{aligned}
 \qquad p=\frac{1-\alpha}{k}. \tag{2}
\] Write \[
 B_k=\operatorname{sgn}\left(Z_{a(k)}(\alpha)^2-(1-kp^2)^{a(k)}\right). \tag{3}
\]

\textbf{Theorem.} For every sufficiently large fixed \(k\), (2) has a unique solution in the stated interval, \(B_k\ne0\), and for every fixed integer \(d\ge3\), \[
 \Pr(\chi(G_{n,d})\le k)\ \longrightarrow\
 \begin{cases}
 1,& d<a(k),\ \text{or }d=a(k)\text{ and }B_k=+1,\\
 0,& d>a(k),\ \text{or }d=a(k)\text{ and }B_k=-1 .
 \end{cases} \tag{4}
\] Consequently for every sufficiently large fixed \(d\), writing \(j=\min\{k\ge3:a(k)\ge d\}\), \[
 \boxed{\quad
 \Pr\left(\chi(G_{n,d})=
 j+\mathbf1_{\{d=a(j),\,B_j=-1\}}\right)\longrightarrow1 .
 \quad} \tag{5}
\] To use the rule when \(d\) is given, first find the smallest \(j\) with \(d\le a(j)\). Fewer than \(j\) colours fail. If \(d<a(j)\), use \(j\) colours. Only if \(d=a(j)\) must one evaluate a sign: \(+1\) still gives \(j\), and \(-1\) gives \(j+1\). In the proof, the increasing locator guarantees that \(j+1\) colours suffice in the last case. Thus (1) locates an \textbf{integer to test}; it is not an estimate of a real-valued threshold.

\section{Proof at and away from the exceptional degree}\label{proof-at-and-away-from-the-exceptional-degree}

The proof has three steps.
\begin{enumerate}
\item Locate the integer \(a(k)\), prove it increases, and exclude zero boundary score.
\item For \(d<a(k)\) and \(d>a(k)\) use the two earlier bounds. At \(d=a(k)\), the published noncolourability criterion settles the negative sign. For the positive sign we prove colourability by comparing planted words in the same pairing.
\item Combine the four cases in (4) and search the increasing sequence of locators. This yields the single limiting integer in (5).
\end{enumerate}

After aligning the locator with the earlier bounds and ruling out a zero sign, the positive case needs a graph argument. A positive average count of warning assignments does not give a colouring. The proof counts assignments that actually extend, controls pairs of them on the same half-edge pairing, then conditions on simplicity. Every simple labelled \(d\)-regular graph has the same number of pairings, so that last step gives precisely \(G_{n,d}\).

The calculation in this section uses a short-cycle conditioning argument to control that restricted count.

Technical inputs: \hyperlink{proof1}{Marked Pairings} supplies the local-limit framework. \hyperlink{proof2}{Warning I} states the global reduction in a narrower window. \hyperlink{proof3}{Warning II} supplies the low-overlap inequality using the local calculation in Warning II §§3--5. The corresponding estimates in \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/er/attachments/ER-BUDGET.md}{ER V} and \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/er/attachments/ER-PINS.md}{ER VI} deal with nonidentical ports. The calculations below extend that reduction to the full locator (1) and include the ordinary overlap estimate from Warning I §6.

By Taylor expansion, \[
 a(k)=(2k-1)\log k-c,\qquad
 \tfrac12-o(1)\le c\le\tfrac32+o(1).
\] Indeed \(-\log(1-1/m+1/m^2)=1/m-1/(2m^2)+O(m^{-3})\), and \((2k-1)\log k=2m\log m+\log m+2+O(m^{-2})\). Write \(C_k=(2k-1)\log k\). The integer step gives \(d\le C_k-3/2+o(1)\) below the candidate and \(d\ge C_k-1/2-o(1)\) above it. Thus \(d<a(k)\) is covered by CEH's lower side because \(3/2>2\log2\); \(d>a(k)\) is covered by its upper side. This uses only fixed positive slack.

At \(d=a(k)\), \(Z_j,Y_j\) are the probabilities of at least one or at least two missing hard colours, respectively, in \(j\) iid inputs with wildcard probability \(\alpha\) and probability \(p\) for each hard colour. These formulas follow by inclusion-exclusion. With \(L=\log m\), throughout the interval in (2) and \(j=d-O(1)\) the first three binomial moments of the missing count \(M_j\) are \[
 \frac{1+O(L/m)}{m},\qquad \frac{1+O(L/m)}{2m^2},
 \qquad O(m^{-3}).
\] They equal \(\binom ki(1-ip)^j\). It follows that \(Y_{d-1}/Z_{d-1}=(1+O(L/m))/(2m)\) uniformly, proving existence. The derivative of \(\Pr(M_j\ge h)\) is \(j(h/k)\Pr(M_{j-1}=h)\): change one independent input from a uniform hard colour to a wildcard. For \(h=1,2\) this gives \((Y_{d-1}/Z_{d-1})'=O(L/m)\), proving uniqueness. Warning I §1 proves algebraically that (3) is nonzero: the two polynomial identities in \(1/p\) have integer coefficients and cannot share a root, as reduction modulo a prime dividing \(k-1\) shows. A negative sign proves noncolourability by ACG.

Suppose therefore \(B_k=+1\). Let \(q=1-kp^2\) and \(\Sigma=\log Z_d-(d/2)\log q\), the exponential growth rate in Warning I. In the present range, \[
 s_*=\log k+\tfrac d2\log(m/k)=\frac{c}{2m}+O(L/m^2),
 \qquad
 \Sigma=s_*-\frac1{2m}+O(L/m^2). \tag{6}
\] For the second relation, divide \(Z_d\) by \(k(1-p)^d\): the ratio is \(1-1/(2m)+O(L/m^2)\) by the factorial moments above. The remaining difference from \(s_*\) is \(d[\log(1+\alpha/m)-\tfrac12\log(1+(2\alpha-\alpha^2)/m)]=O(L/m^2)\). Hence \(\Sigma>0\) forces \(c\ge1-O(L/m)\).

Here are the checks for the broader range of degrees in the proof.

\begin{itemize}
\tightlist
\item
  The inputs to Warning I §§1--5 and §7 and to Warning II are unchanged. They use \(d=2mL+L+O(1)\), the displayed factorial moments for \(d-O(1)\) inputs, and \((1-p)^d=(1+O(L/m))/m^2\). These estimates hold uniformly here. In particular all constants in the low-overlap proof use only \(d=2mL+O(L)\), the near-uniform port and centre laws, and those elementary occupancy estimates. The sign \(\Sigma>0\) is needed in Warning I for a fixed \(k,d\), \textbf{not} with a uniform positive lower bound as \(k\) increases.
\item
  Write \(D\) for relative entropy and \(U_t\) for the uniform law on \(t\) elements. In Warning I §6 an ordinary balanced pair of proper colourings has limiting doubly stochastic overlap \(X\) after multiplying its frequency matrix \(r\) by \(k\). Its excess exponent above \(2s_*\) is at most the mean over rows, or equivalently columns, of \[
   G_0(v)=-D(v\|U_k)+\tfrac d2\sum_i v_i\log[k(m-1+v_i)/m^2].
  \] Here \(i,j\) index pairs of colours, and \(h_i(j)\) is the conditional probability that the other end has pair \(j\) given \(i\). Compatibility requires a different colour in both coordinates. The excess rate before optimization equals \((d/2-1)D(r\|U_{k^2})-(d/2)\sum_i r_iD(h_i\|U_{m^2})\) by the pairing factorial formula for directed colour counts (independent ordered requests maximize the star entropy). Replace \(h_i\) by the law proportional to \(X_j\) on compatible \(j\) in the entropy test. Its normalizer is \(m-1+X_i\) and reversal gives \(\sum_{ij}r_i h_{ij}\log(kX_j)=D(r\|U_{k^2})\). This gives \(G_0\) as stated, including zero entries by support restriction.
\item
  The only change in the numerical estimates of §6 is to use \(s_*\ge1/(2m)-O(L/m^2)\) in the upper bound on large lines. This is precisely the consequence of \(\Sigma>0\) in (6); all other estimates and the uniform gap \(.39/k\) remain unchanged. Count incidences between warning pairs and balanced extension pairs in two ways. By Warning I (6), each copy contributes at least \((\log 2)/(2m)-O(L/m^2)\) to the exponential rate of the number of extensions. Conversely, each extension pair comes from at most \(\exp(o(n))\) warning pairs by Warning I §4. Subtracting both extension gains from the ordinary pair bound gives an exponent at most \[
   2s_*-.39/k-(\log2)/m+O(L/m^2)+o_n(1)
   =2\Sigma+\frac{1-\log2-.39+o_m(1)}m+o_n(1).
  \] This is \textbf{strictly below \(2\Sigma\)}, which is all that is required. It need not be negative in absolute terms in the broadened range.
\item
  The close pairs cost at most \(\exp(n\Sigma+o(n))\) by planted expansion. On the low hard-overlap pairs, Warning II proves strict entropy loss away from the planted product. The star and edge count ratio, spectral check, conditional lattice limit and splitting the forbidden residual cycles in Warning I §§3,7 therefore apply. With high probability conditional on simplicity a counted assignment with an acyclic residual graph exists. Warning I §4 extends it to a proper \(k\)-colouring.
\end{itemize}

This proves (4). The real argument of the ceiling in (1) is increasing for \(k\ge3\): the numerator increases and the positive denominator decreases. Consecutive differences tend to infinity by the same expansion. For sufficiently large \(d\) the minimizing \(j\) and \(j-1\) in (5) are both in the range of (4), and \(a(j+1)>a(j)\). Thus \(j-1\) colours are excluded, \(j+1\) suffice, and (4) decides exactly when \(j\) suffice. This proves (5). \(\square\)

\section{Exact evaluation}\label{exact-evaluation}

\href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/regular/attachments/regular_colour_rule.py}{\nolinkurl{regular_colour_rule.py}} uses only Python integers. For \(R=m^2-m+1\), \(a(k)\) is the first integer \(a\ge2\) for which \(m^{4a-6}>R^{2a-1}\); equality cannot occur because \(\gcd(m,R)=1\). For the possible boundary degree it brackets (2) with denominators \(5m\cdot2^j\), using exact inclusion-exclusion. At each bracket \([l,u]\), both \(Z_d(\alpha)\) and \(q(\alpha)\) are nondecreasing. A positive comparison of \(Z_d(l)^2\) to \(q(u)^d\), or a negative comparison of \(Z_d(u)^2\) to \(q(l)^d\), certifies the sign on the \textbf{whole} interval. The bisection terminates by the nonzero result, with no closeness assumption between a real threshold and an integer.

Run the script with a list of colour numbers for the boundary signs, or with the option \texttt{-{}-degree} followed by degrees for (5). Its outputs are arithmetic values of the rule. The script does not certify that a small input lies above the asymptotic cutoff. In particular an absent bracket at a small input is reported, not silently extrapolated. A negative ACG test at any integer degree is independently sufficient for noncolourability, but a positive arithmetic test at a small \(k\) cannot by itself invoke our lower theorem.

\lead{Two arithmetic examples.}
The following intervals bracket a root of (2) for each example. At \(k=23\) even the lower bound for \(Z_d^2\) beats the upper bound for \(q^d\). At \(k=24\) the reverse separation holds.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
\(k\) & \(d=a(k)\) & interval for \(\alpha\) & \(B_k\) & value returned by (5)\\
\midrule
23 & 140 & \([34,35]/1760\) & \(+1\) & 23\\
24 & 149 & \([16,17]/920\) & \(-1\) & 25\\
\bottomrule
\end{tabular}
\end{center}
These are evaluations of the rule. They do not establish that the asymptotic theorem applies at either of these two degrees.

\section{Finite checks and formal statements}
\lead{Arithmetic and lists.}
\href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/regular/attachments/ARITHMETIC.md}{Arithmetic of the fixed point} gives a monic polynomial proof valid for all \(k,d\ge3\). The \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/Regular/Arithmetic.lean}{arithmetic module} and \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/Regular/Occupancy.lean}{occupancy module} prove the strict comparison in (3) at any solution of the cross-multiplied equation (2) with \(p\ne0\). The recurrence for hitting all designated colours is used in place of the alternating sums.

\href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/Regular/Forest.lean}{Forest} constructs a legal colouring from the message update rule, nonempty lists and acyclicity of the residual graph, for every finite simple graph. \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/Regular/Support.lean}{Support} strengthens the uniqueness argument of Warning I §4. Write \(L_M(v)\) for the available colours at \(v\) in assignment \(M\). Suppose \(M,N\) both admit a common list selection \(f\), even without assuming \(f\) proper. If the residual graph of \(M\) is a forest, then \[
 L_M(v)\subseteq L_N(v)\qquad\text{for every }v.
\] Indeed a message of \(N\) removing an element of \(L_M(v)\) must come from a neighbour \(w\) with that selected colour. Both endpoints are soft in \(M\) because the lists intersect. Choose a second colour in \(L_M(w)\) different from \(f(w)\). By the update at \(w\) this colour arrives in \(N\) from a vertex other than \(v\). Thus every such directed edge has a predecessor distinct from its reversal, impossible in a finite forest by leaf deletion. If both residual graphs are forests then the entire lists coincide.

\href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/Regular/Locator.lean}{Locator} gives a direct proof that \(a(k+1)>a(k)\) for \emph{every} \(k\ge3\). In fact with \(x=k-1\) and \(r(x)=x^2/(x^2-x+1)\), \[
  0<\log r(x+1)\le\log r(x)\le r(x)-1\le\frac{2}{x+1}
  \le2\log\frac{x+1}{x}.
\] Here both logarithm bounds follow from \(\log t\le t-1\). Thus the expressions inside the ceilings are at least one apart. This also proves that the search in (5) terminates. \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/Regular/Distribution.lean}{Distribution} implements uniform counting on simple labelled regular graphs and the parity-restricted limit. \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/Response/Regular.lean}{The final inference} from (4) to (5) works whenever \(d>a(K)\) and (4) holds at this \(d\) for all \(k\ge K\ge3\).

\lead{Scope of the Lean proof.}
In Lean~4.34.1 the \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/proofs/regular/DotRegularActualFinal.lean}{final declarations} \texttt{regular\_sides\_actual} and \texttt{regular\_chromatic\_actual} give (4) and (5) for the uniform simple graph without external estimates as hypotheses. That proof uses direct pairing estimates. On the lower side it treats \(a(k)-1\) and \(a(k)-2\) separately and transfers down by two degrees, covering both parities. The printed proof instead uses CEH off the candidate and small-subgraph conditioning at positive sign. The \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/regular/attachments/VERIFICATION.md}{statement index} and \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/lean/lean-4.34.1/proofs/regular/REPLAY.md}{replay instructions} describe the formal route. The formalization concerns the conclusions and does not certify every intermediate argument in this presentation.

\bigskip
\phantomsection\clearpage
\tableofcontents
\bigskip

\lead{Numbering.} In the proof supplement, formula and subsection numbers restart in each chapter. An unqualified reference there is local to the chapter. References to the main text say so explicitly. Blue links lead to the corresponding chapter, publication or versioned source.
\pagestyle{myheadings}
\clearpage
\phantomsection\hypertarget{proof1}{}
\addcontentsline{toc}{section}{Marked pairings: a star/edge local limit and cycle cancellation}
\markright{\small\sffamily\color{linkink}Marked pairings / Local limits}
\kicker{PROOF SUPPLEMENT}
\section*{Marked pairings: a star/edge local limit and cycle cancellation}\label{aux1-marked-pairings-a-staredge-local-limit-and-cycle-cancellation}

In the application, ports must match by deterministic reversal. The positive interaction hypothesis below need not hold for that rule. Warning I §3 rechecks the lattice, spectral and self-reversal conditions when applying the local argument of §§3--5.

The following local limit theorem decouples the global exponential-rate problem from the local lattice problem. Marks may be deterministic functions of an entire star, so the star covariance need not be nonsingular. Only the edge interaction on the allowed port states must be strictly positive.

\subsection*{1. Setting and result}\label{aux1-setting-and-result}

Fix \(d\ge3\) and a connected, nonbipartite simple graph of compatible colours, regular of degree \(\ell\) on \(s\) vertices. For each colour \(i\) use an exchangeable, strictly positive probability law \(\pi_i\) on ordered words of \(d\) compatible colours, with uniform one-port law. Attach a deterministic mark to each port of a word by a permutation-equivariant rule. A directed port state is \(a=(i,j,t)\): source colour, requested colour and mark. Retain exactly the marks attainable at \((i,j)\). Denote their conditional law by \(p_{ij}\). Let \(\pi\) be the law of a uniform source and one word at that source; its random port has law \(\varpi_a=p_{ij}(t)/(s\ell)\).

For every compatible pair let \(K_{ij}(t,u)=K_{ji}(u,t)>0\) satisfy \(\sum_u p_{ji}(u)K_{ij}(t,u)=1\). Define self-adjoint Markov operators on \(L^2(\varpi)\) by \[
 R_{(i,j,t),(j,i,u)}=p_{ji}(u)K_{ij}(t,u),\qquad
 T_{ab}=\Pr_\pi(\text{port 2}=b\mid\text{port 1}=a), \tag{1}
\] with zero for nonreverse colour pairs in \(R\). In particular \(R\) need \textbf{not} square to one. Write \(D=d-1\) and \(\mathcal B=RT\).

On a uniform pairing of \(N=dn\) labelled sockets, count compatible colourings with the product of the vertex weights \(\ell^d\pi_i(\text{word})\) and the edge weights \(K_{ij}(t,u)\). Call this count \(Y\). One may restrict the centre profile to distance at most \(n^{-3/10}\) per entry from uniform, or impose analogous empirical star restrictions about \(\pi\). In two replicas use the product weights and the two separate restrictions, \textbf{not} a restriction on joint profiles. For a moment the alphabet, probabilities and operators are replaced throughout by their corresponding tensor powers, e.g.~\(\mathcal B_2=\mathcal B_1\otimes\mathcal B_1\). We assume the two type graphs satisfy the graph hypotheses, as holds for \(K_k\), \(k\ge3\).

Here is the global hypothesis to check in each moment. For any limiting empirical star law \(\nu\) satisfying the restrictions, let \(r_i\) be its centre law, \(h_{ij}\) its average conditional request law, and \(A_{ij}\) the conditional mark law among requests \(i\to j\). Require \(r_i h_{ij}=r_j h_{ji}\). For zero masses drop the associated terms. Set \[
 \begin{split}
 \Phi_{ij}(A,B)&=\max_{\gamma\text{ coupling }A,B}
   \{\mathbb E_\gamma\log K_{ij}-D_{\rm KL}(\gamma\|A\otimes B)\},\\
 \mathcal F(\nu)&=-D_{\rm KL}(\nu\|\pi)
 +\frac d2\left[D_{\rm KL}(r\|U_s)+\sum_i r_i D_{\rm KL}(h_i\|U_\ell)
   +\sum_{ij}r_i h_{ij}\Phi_{ij}(A_{ij},A_{ji})\right].
 \end{split}\tag{2}
\] Assume \(\mathcal F(\nu)<0\) unless \(\nu=\pi\). There \(\mathcal F=0\), since the coupling \(p_{ij}\otimes p_{ji}\) tilted by \(K_{ij}\) has the correct marginals and \(\Phi_{ij}=0\). A useful bound, directional in its two arguments, is \[
 \Phi_{ij}(A,B)\le\sum_t A_t\log\sum_u B_u K_{ij}(t,u)
                 \le\log\sum_{t,u}A_t B_u K_{ij}(t,u). \tag{3}
\] The first bound discards the opposite marginal constraint after conditioning on \(t\).

\textbf{Theorem.} Assume (2) in both moments. On the nonconstant space in one replica, suppose all eigenvalues of \(\mathcal B\) have modulus \(<1/\sqrt D\) and no positive real eigenvalue is \(\ge1/D\). Then through all \(dn\) even, in the pairing model, \[
 \mathbb E Y^b=(1+o(1))
 [s^n(\ell/s)^{N/2}]^b\,
 \det{}'(I-D\mathcal B_b)^{-1/2},\qquad b=1,2, \tag{4}
\] where \(s,\ell\) on the right are the one-replica parameters and the prime removes the constant. If the colour graph also contains a triangle, then on conditioning the graph to be simple, \(Y>0\) with high probability. In particular, no additional integrality conditions on \(n\) occur. The implicit error is for fixed data throughout.

\subsection*{2. An exact ratio of lattice probabilities}\label{aux1-an-exact-ratio-of-lattice-probabilities}

Use the notation of a single moment, absorbing all replicas into its alphabet. Let \(C\) be the vector of port counts from \(n\) iid stars of law \(\pi\). Write \(P_0\) for the law of counts in \(N\) iid single ports of law \(\varpi\), and \(P_e\) for the law of the two endpoint counts added over \(N/2\) iid ordered edges of law \(\mu(a,b)=\varpi_aR_{ab}\). Then \[
 \frac{\mathbb E Y}{s^n(\ell/s)^{N/2}}
   =\mathbb E_{\pi^{\otimes n}}
       \left[\mathbf1_{\rm restrictions}\frac{P_e(C)}{P_0(C)}\right]. \tag{5}
\] Indeed the marks and requests are fixed by the stars. For any given counts, a random socket permutation read in consecutive pairs has the same label law as iid ports conditional on those counts. On an allowed reverse pair the edge likelihood ratio relative to two iid ports is \(s\ell K_{ij}\) and is otherwise zero. The vertex factors \(s^n\ell^N\) give exactly (5).

The exponential cost in (5) at empirical star law \(\nu\) is at most \(\mathcal F(\nu)\). To see this, let \(z_{ijt}=r_i h_{ij}A_{ij}(t)\). The denominator costs \(ND_{\rm KL}(z\|\varpi)\) in negative log probability, up to \(O(\log n)\). For the numerator minimize edge divergence from \(\mu\) with averaged endpoint law \(z\). One may symmetrize, giving both marginals \(z\) and enforcing reversal. The chain rule gives the colour pair divergence \(D_{\rm KL}(r\|U_s)+\sum r_iD_{\rm KL}(h_i\|U_\ell)\), plus the two mark marginal divergences and minus the average of \(\Phi_{ij}\). After multiplication by \(N/2\) and subtraction from the denominator cost the mark divergences cancel. The empirical stars cost \(nD_{\rm KL}(\nu\|\pi)\). All alphabets are fixed; all type counts are polynomial in \(n\). Equivalently work on the compact joint set of star and edge laws, using continuous entropies there. Thus outside any fixed neighbourhood of \(\pi\) the contribution is exponentially negligible. This also applies to a fixed number of prescribed stars and ports as in §5: any limiting profile has the same constraints and fixed-size perturbations do not affect the exponential rate.

\subsection*{3. Reversal lattice and conditional limit}\label{aux1-reversal-lattice-and-conditional-limit}

Use the centred Hilbert space \(\mathcal H=L^2_0(\varpi)\); associate to counts \(c\) the standardized vector \[
 X_a=\frac{c_a-N\varpi_a}{\sqrt N\,\varpi_a}\in\mathcal H.
\] The covariance operators in these coordinates for iid single ports, edges, and stars are respectively \[
 I,\qquad E=I+R,\qquad S=I+DT .\tag{6}
\] These follow by testing sums of a centred function, using exchangeability of ports in a star. Let \(\mathcal A\) be the \(h=s\ell/2\) dimensional space of antisymmetric colour-pair functions constant in the mark. It is exactly \(\ker E\): an edge sum with zero variance requires opposite values on every admissible ordered edge and every mark choice. Write \(\mathcal K=\mathcal H\ominus\mathcal A\). The condition \(X\in\mathcal K\) means the integer differences \(Y_{ij}=c_{ij*}-c_{ji*}\), one per unordered colour pair, all vanish.

Three lattice details matter.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For a single port the vector of differences is a signed coordinate vector. For one star it is a sum of \(d\) such vectors with the same source. Both increment laws have support differences generating exactly the index-two sublattice of \(\mathbb Z^h\) of even coordinate sum. For the single port this is immediate. For a star, a torus character constant over the support has phase factors \(z_{ij}=z_{ji}^{-1}\); comparing words differing in one letter forces all factors at a given source equal. Connectedness and an odd cycle force all factors to be the same sign. Thus the annihilator has just two elements, proving the assertion. The total coset contains zero for every \(N\) even. In particular \(S_{\mathcal A\mathcal A}\) is positive definite.
\item
  Inside the equations of total mass and zero differences, the support differences of an iid edge generate the full integer tangent lattice. One can change a mark freely on either side, then move both endpoints from any one unordered colour pair to any other. These moves span exactly that lattice. The iid single-port law has full lattice at fixed total mass. Conditioning it on zero differences gives exactly the same tangent lattice as the edge law, with no residual index.
\item
  The full star counts need not have full lattice or full covariance. Write \(\mathcal J=\operatorname{im}S\). The support differences generate a lattice of full rank in \(\mathcal J\) in the fixed linear coordinates before division by \(\sqrt N\). Its projection to \(\mathcal A\) has rank \(h\) by item 1. The kernel lattice has rank \(\dim\mathcal J-h\) in \(\mathcal J\cap\mathcal K\), by using the integer difference map. Only this actual lattice is used for star tail bounds.
\end{enumerate}

For clarity, the local limit facts used below follow from finite-support Fourier inversion. In basis coordinates of the increment difference lattice the characteristic function has modulus below one away from zero on the torus. At zero expand it through second order and rescale, with a Gaussian majorant. This gives the usual Gaussian density times cell volume uniformly on bounded standardized sets, including translated cosets. For an upper or lower estimate of a point with \(X=o(\sqrt N)\), tilt by the small real parameter setting the desired mean; it exists on the actual covariance support by the inverse function theorem. The same Fourier argument is uniform for small tilts. The rate has the Gaussian quadratic term plus \(O(\|X\|^3/\sqrt N)\) by Taylor expansion. These statements concern feasible lattice translates; a zero numerator outside its lattice needs no upper estimate.

By item 1, the identical covolume factors cancel to give \[
 \frac{\Pr_{\rm stars}(Y_{\cdot}=0)}{P_0(Y_{\cdot}=0)}
 \longrightarrow \det(S_{\mathcal A\mathcal A})^{-1/2}. \tag{7}
\] Here \(Y_\cdot\) denotes the vector of differences, not the weighted count. Conditionally on those differences being zero the star vector \(X\) tends to a centred Gaussian on \(\mathcal K\) of covariance \[
 S_c=S_{\mathcal K\mathcal K}
      -S_{\mathcal K\mathcal A} S_{\mathcal A\mathcal A}^{-1}S_{\mathcal A\mathcal K}.
\] One may see this by applying Fourier inversion only in the difference coordinates, leaving a fixed characteristic-function parameter on \(\mathcal K\) scaled by \(1/\sqrt N\). The two lattice peaks contribute equally and cancel after division by the probability of zero; integrating the limiting joint Gaussian characteristic function in the difference coordinates gives the displayed Schur complement. Equivalently restrict the joint lattice Gaussian in item 3 to the zero-difference slice and normalize. Its support is \(\mathcal J\cap\mathcal K\), and its precision there is the restriction of \(S^+\) as a quadratic form, with \(+\) denoting the pseudoinverse.

By item 2 the conditional iid count law and edge law have a common cell volume. With \(E_{\mathcal K}=E|_{\mathcal K}>0\) and \(W=I_{\mathcal K}-E_{\mathcal K}^{-1}\), their ratio on bounded standardized sets is \[
 \frac{P_e(c)}{P_0(c\mid Y_{\cdot}=0)}
 =(1+o(1))\det(E_{\mathcal K})^{-1/2}
    \exp(\langle X,WX\rangle/2) . \tag{8}
\] For the iid law the conditional quadratic form is the identity on \(\mathcal K\); the normalization follows by summing the lattice Gaussian over the slice.

\subsection*{4. Quadratic stability and constants}\label{aux1-quadratic-stability-and-constants}

On \(\mathcal H\), the determinant identity is \[
 \det(I-DTR)=\det(S_{\mathcal A\mathcal A})\,\det(E_{\mathcal K})
       \det(I_{\mathcal K}-S_cW). \tag{9}
\] In fact \(I-DTR=E-SR\), and \(R|_{\mathcal A}=-I\). Taking the Schur complement of its \(\mathcal A\mathcal A\) block gives \(E_{\mathcal K}-S_cR|_{\mathcal K}\), proving (9).

The Gaussian integral in (8) is finite. Replace \(S\) by \(S(t)=I+tDT\), \(0\le t\le1\), and take the corresponding Schur complements. All \(S(t)\) are positive semidefinite by convexity, with positive definite \(\mathcal A\mathcal A\) block. In (9) the left side becomes \(\det(I-tDTR)\) and is nonzero: for one replica this is the positive-real-eigenvalue assumption, and in two replicas each new nonconstant eigenvalue is either an old one or a product of two old nonconstant eigenvalues. Thus \(I-S_c(t)^{1/2}W S_c(t)^{1/2}\) stays nonsingular. It is positive at zero by \(I-W=E_{\mathcal K}^{-1}>0\) and hence positive throughout by continuity. At \(t=1\) this gives strict positivity of \(\langle X,S^+X\rangle-\langle X,WX\rangle\) on the nonzero vectors of \(\mathcal J\cap\mathcal K\).

Here is a tail justification for using the Gaussian integral. In a sufficiently small fixed neighbourhood of the mean, the conditional star mass at any point of the zero-difference lattice is bounded by \[
 C N^{-(\dim\mathcal J-h)/2}
 \exp[-\langle X,S^+X\rangle/2+\epsilon\|X\|^2]
\] by the tilted estimate of §3 and (7). The ratio in (8) is bounded there by \(C\exp[\langle X,WX\rangle/2+\epsilon\|X\|^2]\). Choose \(\epsilon\) below one quarter of the strict quadratic margin. The product has uniformly negligible tails as \(\|X\|\to\infty\) by Gaussian summation on the lattice in item 3. Its translate may vary with \(n\), without affecting the bound. Outside the fixed neighbourhood use (2) and §2. The empirical star and centre restrictions can be dropped inside any bounded standardized window: failure of a separate restriction has probability at most \(C\exp(-c n^{2/5})\) by bounded differences under iid stars, and conditioning on zero differences costs only a polynomial. Combining (7), (8), the conditional Gaussian expectation and (9) proves (4), since \(TR\) and \(RT\) have the same characteristic polynomial.

\subsection*{5. Simple conditioning}\label{aux1-simple-conditioning}

For a fixed union of specified socket cycles on distinct vertices, with \(j\) prescribed edges in total, first draw the stars on those vertices. The factor for the prescribed pairings is \(\prod_{a=1}^j(N-2a+1)^{-1}\) in the original pairing, and the specified port pairs must be reverse-compatible. In the normalized expression (5), each such pair instead of entering the residual lattice ratio contributes its likelihood \[
 \frac{\mu(a,b)}{\varpi_a\varpi_b}
   =\frac{R_{ab}}{\varpi_b}
   =s\ell\,\mathbf1_{\rm reverse}K_{ij}(t,u)
\] in addition to the pairing probability. The residual ratio uses \(N-2j\) ports, the remaining iid stars and a bounded number of fixed ports. Equations (7)--(9) and the tail argument are unchanged: the translated parity is correct because the total residual count is even, bounded offsets vanish in standardized coordinates, and the fixed-dimensional lattice upper bounds are uniform in the finitely many offsets. The normalized residual expectation is therefore \((1+o(1))\) times the same determinant factor. This argument gives a bounded factor also for arbitrary fixed overlapping prescriptions.

At a cycle vertex the two designated port states have joint law \(\varpi_a T_{ab}\). Multiplying edge likelihoods and summing the port states thus gives \(\operatorname{tr}(\mathcal B^j)\) on a single cycle of length \(j\) and the product on a disjoint union. The ordinary pairing counts of cycles of length \(j\), including loops and double edges for \(j=1,2\), converge jointly for finitely many lengths to independent Poisson variables of means \(\lambda_j=D^j/(2j)\). Indeed on \(j\) distinct vertices there are \((n)_j[d(d-1)]^j/(2j)\) choices of an unoriented socket cycle; factorial products with overlapping distinct cycles have more edges than vertices and are negligible by the pairing probability. The same argument under \(Y\)-bias gives means \(\lambda_j(1+\delta_j)\) with \(\delta_j=\operatorname{tr}(\mathcal B_1^j)-1\). Only the loop trace vanishes when the colour graph is complete on at least three vertices: all word and allowed edge weights are positive, and each closed compatible colour walk can be realized with two specified ports at its successive vertices. More generally the same conclusion holds whenever closed walks of all lengths \(j\ge2\) exist; \textbf{we include that condition for the simple-graph conclusion}. Even closed walks always exist; a triangle supplies all odd lengths from three on.

By tensoring and cancelling the single-replica determinants in (4), \[
 \lim_n\frac{\mathbb E Y^2}{(\mathbb E Y)^2}
   =\exp\left(\sum_{j\ge1}\lambda_j\delta_j^2\right).
\] Here the log series needs expansion only on the products of two nonconstant modes, where it converges absolutely by the spectral hypothesis. This equality implies the usual small-subgraph conditioning conclusion directly: project \(Y/\mathbb E Y\) onto bounded functions of finitely many cycle counts. The limiting Poisson likelihood for the first \(J\) counts is \(\prod_{j\le J}e^{-\lambda_j\delta_j}(1+\delta_j)^{Z_j}\), whose squared norm is \(\exp(\sum_{j\le J}\lambda_j\delta_j^2)\). Truncate the counts to finite boxes before passing to limits, then let the boxes and \(J\) grow. The preceding second-moment equality makes the residual squared norm arbitrarily small. The limiting likelihood martingale converges in \(L^2\) and is strictly positive when loops and doubles are absent: the log tail converges by \(\sum\lambda_j\delta_j^2<\infty\), Taylor expansion and independence. Approximation by the finite likelihoods now gives \(\Pr(Y=0,\ \text{simple})\to0\), and simplicity has a positive limiting probability. This proves the theorem.

\clearpage
\phantomsection\hypertarget{proof2}{}
\addcontentsline{toc}{section}{Warning I. A sharp regular-colourability reduction, including the equality case}
\markright{\small\sffamily\color{linkink}Warning I / Extending the warnings}
\kicker{PROOF SUPPLEMENT}
\section*{Warning I. A sharp regular-colourability reduction, including the equality case}\label{aux2-warning-i.-a-sharp-regular-colourability-reduction-including-the-equality-case}

\emph{Range.} This chapter starts in the narrower window. For the full candidate range see the estimates after (6) in \hyperref[proof-at-and-away-from-the-exceptional-degree]{§2 of the main text}.

This part reduces the problem to the information inequality (4), proved in \hyperlink{proof3}{Warning II}. The motivation is the \href{https://arxiv.org/abs/1812.09691}{ACG upper criterion} and the warning-cover approach to colouring, e.g.~\href{https://arxiv.org/abs/1305.0177}{Coja-Oghlan}. The local-limit input is \hyperlink{proof1}{Marked Pairings}.

Fix \(k\) large, \(m=k-1\), \(L=\log m\), \(d=(2k-1)\log k-1+O(L/m)\) an integer. The graph has \(n\) labelled vertices of degree \(d\), \(N=dn\) even, and we first use a uniform pairing of its distinct sockets. The limit in \(n\) is always taken first. All entropy logarithms are natural.

\subsection*{1. Messages, first moment and an arithmetic exclusion}\label{aux2-messages-first-moment-and-an-arithmetic-exclusion}

The alphabet is \(\mathcal C=[k]\cup\{*\}\). Put \(\vartheta_*=\alpha\), \(\vartheta_i=p=(1-\alpha)/k\) for colours \(i\). For \(t\) iid inputs of law \(\vartheta\), write \(M_t\) for the number of missing \textbf{colours}, \(Z_t=\Pr(M_t\ge1)\). Choose \(\alpha\) solving \[
 \alpha=\Pr(M_{d-1}\ge2)/Z_{d-1},\qquad
 \alpha=(1+O(L/m))/(2m). \tag{1}
\] Indeed throughout \([.4/m,.6/m]\) the first three binomial moments of \(M_{d-1}\) are \((1+O(L/m))/m\), \((1+O(L/m))/(2m^2)\), \(O(m^{-3})\) respectively, by \(\binom ki(1-ip)^{d-1}\). Thus continuity gives such a solution. Any such choice suffices below. Set \[
 q=1-kp^2,\qquad \Sigma=\log Z_d-\tfrac d2\log q. \tag{2}
\]

A valid star is an ordered word \((y_1,\ldots,y_d)\) of incoming messages missing at least one colour. Its centre \(C\) is the unique missing colour when there is exactly one (hard) and \(*\) otherwise (soft). The outgoing message \(x_j\) is the centre computed from the other \(d-1\) inputs. The planted star law \(\pi\) is iid \(\vartheta\) conditioned on validity. Opposite ports of an edge must have reversed states \((x,y)\) and \((y,x)\). By (1), before conditioning the last input, the output from the other \(d-1\) inputs has law \(\vartheta\) given their validity. Therefore \[
 Z_d=qZ_{d-1},\qquad
 \varpi_{xy}=\Pr_\pi[(x_j,y_j)=(x,y)]=\frac{\vartheta_x\vartheta_y}{q}B_{xy},\quad
 B_{xy}=\mathbf1_{\{x=y=*\ {\rm or}\ x\ne y\}}. \tag{3}
\] We call a consistent configuration of stars a warning assignment. This is not by itself a colouring.

\textbf{There is no zero case in (2).} Necessarily \(\Sigma\ne0\) at any solution (1) with \(p>0\) for integers \(k\ge3,d\ge3\). To see this put \(u=1/p\) and \[
 R_j(u)=\sum_{i=1}^k(-1)^{i+1}\binom ki(u-i)^j,
 \qquad Z_j=u^{-j}R_j(u).
\] By (3), \((u^2-k)R_{d-1}(u)-uR_d(u)=0\). Its leading term is \(-ku^{d-1}\) because \(R_j-u^j\) has degree at most \(j-k\) and coefficients divisible by \(k!\), by finite differences of monomials. If \(\Sigma=0\), also \(R_d(u)^2-(u^2-k)^d=0\). For any prime \(\ell\mid k-1\), the first polynomial reduces to \(-ku^{d-1}\) modulo \(\ell\), preserving its degree, while the second has nonzero constant term \(-(-k)^d\) there. Hence they cannot have a common algebraic root: e.g.~the root of the first is integral over \(\mathbb Z_{(\ell)}\) since its leading coefficient is a unit, and reducing above \(\ell\) makes it zero, contradicting the second. This argument uses the exact fixed-point relation, not an asymptotic approximation.

If \(\Sigma<0\), the \href{https://arxiv.org/pdf/1812.09691}{published ACG Theorem 1.1, (1.5), (1.8)} already excludes \(k\) colours whp. The direction to prove is \(\Sigma>0\). Below we reduce it to one inequality.

\subsection*{2. The low-overlap question}\label{aux2-the-low-overlap-question}

For a joint law \(\nu\) on a pair of valid stars, assume both star marginals equal \(\pi\). Let \(H_{ab}\) be the probability at a uniform random port that the two outgoing messages are \(a\in\mathcal C^2\) and the two incoming messages \(b\in\mathcal C^2\). Assume \(H_{ab}=H_{ba}\). Put \(H^\circ=\varpi^{\otimes2}\) with this indexing; let \(r^0\) be the joint law of the two centres. For any sufficiently small fixed \(\eta>0\) the desired statement is

\[
 \boxed{\quad \max_{i,j\in[k]}r^0_{ij}\le\eta/m,\ \nu\ne\pi^{\otimes2}
 \quad\Longrightarrow\quad
 \mathcal F(\nu):=\tfrac d2 D(H\|H^\circ)-D(\nu\|\pi^{\otimes2})<0 .\quad} \tag{4}
\]

\textbf{Reduction theorem.} Suppose (4) holds for some fixed \(\eta>0\) for all sufficiently large \(k\) in this range of degrees with \(\Sigma>0\). Then for such \(k,d\) a uniform simple regular graph is \(k\)-colourable whp. In particular (1)--(2) then classify all these integer degrees, with no exceptional equality case.

We give details because (4) is \emph{not} a request to control all overlaps of arbitrary warnings. The observable will count only a typical subset of warning assignments; a small family of residual obstructions must also be removed at the level of the short-cycle calculation.

\subsection*{3. The exact local calculation}\label{aux2-the-exact-local-calculation}

For one or two replicas draw independent planted stars at the vertices. Write \(C'\) for the counts of directed port states, \(P_0\) for the counts of \(N\) iid ports with law \(\varpi\) (or its replica product), and \(P_e\) for counts in \(N/2\) independent pairs each given by a fresh port of this law and its reversal. The expected number of warning assignments in one replica with any empirical star restrictions, divided by \(e^{n\Sigma}\), equals \[
 \mathbb E_{\pi^{\otimes n}}\left[\mathbf1_{\rm restrictions}
                  \frac{P_e(C')}{P_0(C')}\right]. \tag{5}
\] The two-replica formula is identical with product laws and denominator \(e^{2n\Sigma}\). Indeed the iid star probabilities introduce \(Z_d^{-n}\) and the product of the incoming \(\vartheta\) factors. In a compatible pairing this product equals \(q^{N/2}\) times the product of \(\varpi\) at one port per edge by (3). The edge likelihood ratio versus two iid ports is \(1/\varpi\) on reverse pairs and zero otherwise. Condition a uniform permutation of the sockets on its label counts, as in Marked Pairings. Given the stars and compatibility, different non-self port classes are matched to their reversals by independent uniform bijections; the self class is paired uniformly. This proves (5) and the conditional graph description. The rate of the two-replica expression is (4) by the method of types: the numerator in (5) costs \((N/2)D(H\|H^\circ)\) for symmetric \(H\), and the denominator costs twice that.

We impose the one-star empirical frequency restriction that each probability differ by at most \(n^{-3/10}\) from its planted value, separately in each replica. For the local calculation also impose \(\max r^0_{ij}\le\eta/m\) in two replicas. The one-replica limiting empirical law is fixed; for two, (4) gives strict exponential loss away from product in this restricted region. For a bounded number of prescribed port pairs the same compactness argument applies. The local Gaussian argument of Marked Pairings §§3--5 now applies with \(R\) the deterministic reversal, \(T\) the conditional transition to a second port in the same star, and \(\mathcal B=RT\). Here are the changed hypotheses.

\begin{itemize}
\tightlist
\item
  There is exactly one self-reversing state \((*,*)\) in the single replica, likewise one in the product. The signed differences of the other reverse pairs have \textbf{full} difference lattice in both the single-port and star laws. In the star law the all-wildcard word gives zero. Varying one input gives each basis direction for states with all outputs \(*\). For any desired vector of outputs \(a\), take in each hard coordinate at least two of every colour except the omitted one, and otherwise fill the word with wildcards. In a soft coordinate use all wildcards. A spare wildcard port may be changed to any compatible input \(b\) without changing the outputs. Thus we also have the difference of the directions for \((a,b)\) and \((a,\mathbf *)\), the latter already generated. This works since \(d\ge2m+1\) and \(k\ge3\). Given zero differences and fixed even total, the self-state count is automatically even. The edge increments span the full conditional count lattice by moving a pair from the self state to any reverse pair. Hence there is no residue-class multiplier.
\item
  On the one-replica directed state space, \((\mathcal B g)(y,x)=\mathbb E[g(x_2,y_2)\mid x_1=x,y_1=y]\). Functions of the second coordinate alone are invariant, since given \(x_1=x\) the other inputs do not depend further on \(y_1\). Their transition has an eigenvalue \(-(1-P_{i,*})/m\) on the standard colour subspace and eigenvalue \(P_{*,*}-P_{i,*}\) on the nonconstant two-state subspace, where \(P_{x,*}=\Pr(y_2=*\mid x_1=x)\). These are \(\alpha(1+O(1/m))\) probabilities: use the ratios of the probabilities of a specified unique miss, or of at least two misses, for \(d-2\) versus \(d-1\) draws. Indeed the differences upon adding one draw are bounded by a constant times \(1/m\) times the event probabilities, by the first three missing-colour factorial moments and the corresponding estimates with a specified miss. The second eigenvalue is \(O(m^{-2})\).
\item
  On the quotient take differences \(g(t,v)-g(*,v)=:a_{t,v}\) for \(t\) hard compatible with \(v\). If \(v\) is hard the new difference is a multiple of \(a_{v,t}\): it arises only when \(y_2=t\) is the sole occurrence of \(t\) among the other inputs given output \(v\). This has probability \(O(m^{-3})\), by the specified two-miss probability for \(d-2\) draws, multiplied by \(p\) and divided by the specified single-miss probability for \(d-1\). If \(v=*\), a new difference arises when the \(d-2\) remaining inputs miss exactly \(\{t,u\}\), \(u\ne t\), and \(y_2\notin\{t,u\}\). The corresponding term is \(C\vartheta_{y_2}a_{u,y_2}\), with \(C=\Pr(\text{specified exact two misses at }d-2)/\Pr(M_{d-1}\ge2)=O(m^{-2})\). Thus the diagonal block on the coordinates \(a_{t,*}\) has norm at most \(m C\alpha=O(m^{-2})\); the other terms go to the already bounded hard block. This proves all nonconstant eigenvalues have modulus \(O(1/m)\) and the positive real ones are \(O(m^{-2})\), verifying both spectral inequalities of Marked Pairings.
\item
  All other arguments in Marked Pairings §§3--5 use only the count identity, the difference lattices, the strict rate and the spectra. In particular the singular-star covariance, the bounded offsets for prescribed cycles and the Schur complement are unchanged. The normalized first moment and the normalized two-replica contribution in the low region therefore tend to \(C_b=\det{}'(I-(d-1)\mathcal B^{\otimes b})^{-1/2}\) for \(b=1,2\) respectively. For a prescribed cycle of length \(j\) the multiplier is \(a_j=\operatorname{tr}(\mathcal B^j)\) per replica, with ordinary mean \(\lambda_j=(d-1)^j/(2j)\). One may keep any conditions on its finitely many star words in the finite sum defining this trace, by the same bounded-offset argument.
\end{itemize}

For one replica the full normalized moment therefore has constant \(C_1\) without assuming (4); this defines the \textbf{planted graph law} by biasing with the count and retaining a uniformly chosen counted assignment. Under this law all empirical star counts are typical by the imposed restriction. For events estimated using \emph{unconditioned iid stars}, restricting to a fixed sufficiently small neighbourhood of the planted frequencies gives a likelihood ratio in (5) bounded by \(e^{o(n)}\) if the neighbourhood shrinks to zero, by Stirling's formula. This observation will be used for exponentially unlikely events; for local graph events we instead condition on the stars and use their exact random matchings.

\subsection*{4. Extension, residual cycles and multiplicity}\label{aux2-extension-residual-cycles-and-multiplicity}

Every hard vertex has a colour, the unique missing one; each soft vertex has the list of all missing colours. A soft vertex sends only wildcards. A hard vertex sends its colour except towards an input that alone supplies one of the other colours, in which case it sends \(*\). In particular a hard vertex always sends its colour to a soft neighbour. Two adjacent hard vertices have different colours: if either sends a colour it cannot be the other's colour, and both sending \(*\) is impossible. Hard loops are impossible by the same argument.

Keep just the soft--soft edges with intersecting lists; call this the residual graph, including isolated soft vertices. If it is a forest, proper extensions exist: colour each tree greedily from the root, since lists have size at least two. Other edges are automatically proper. Moreover two warning assignments with residual forests compatible with a common proper extension have the same hard vertices and hard colours. Indeed if a hard vertex of the second assignment is soft in the first, some colour in its first list other than its extension colour must arrive as a hard message in the second. Its sender cannot be hard in the first assignment: a hard neighbour there would already have forbidden its extension colour. The sender is thus another new hard vertex and their first lists intersect. Since the sender sends a hard message in the second assignment, its other inputs suffice to supply every colour except its own. We may repeat the argument without retracing the same edge. This produces an infinite nonbacktracking walk in a finite forest, impossible. Interchanging the assignments proves the claim.

Given the hard assignment, all hard--soft and soft--soft messages are determined. Within each hard bichromatic subgraph, a directed edge sends the hard colour iff some incoming edge of the opposite colour, other than its reverse, sends a hard colour. Thus the hard-message bits satisfy the Boolean OR recursion on the directed nonbacktracking edge graph. Each strongly connected component containing a directed cycle is constant in these bits, and given those bits all other components are determined by topological order. A cyclic component contains a graph cycle using its directed edges: extract a shortest repeated-vertex segment of a nonbacktracking closed walk. Distinct cyclic components use disjoint directed edges. Consequently on a graph having \(o(n)\) cycles up to a slowly growing length \(g_n\to\infty\), the number of choices over \emph{all} colour pairs is at most \(2^{o(n)}\): at most twice the number of short cycles plus \(dn/g_n\) components. This graph property holds whp in the planted law by §3 for each fixed length and a diagonal choice of \(g_n\). We may impose a deterministic bound \(o(n)\) on these cycle counts by the same choice.

We detail the residual estimates under the planted law. All soft--soft ports are precisely the self state \((*,*)\), paired uniformly. For each soft vertex \(v\) write \(s_v\) for its number of those ports, \(\Lambda_v\) its list, and \(t_v=|\Lambda_v|\). Put \(M=\sum s_v\). With errors \(o_n(1)\) at fixed \(k,d\), the following quantities are determined by the planted star law: \[
 \frac{\#\mathrm{soft}}n=\alpha_0=\frac{1+O(L/m)}{2m},\qquad
 M/n=d\alpha^2/q=\Theta(L/m),\qquad
 \frac{\sum s_v(s_v-1)t_v^2}{M}=O(L).
\] To check the last, prescribe two wildcard inputs and use \(\mathbb E[M_{d-2}^2\mathbf1_{\{M_{d-2}\ge2\}}]=O(m^{-2})\) before dividing by \(Z_d=\Theta(1/m)\). The same argument with one prescribed input gives \(\sum s_v t_v/M=O(1)\). Colour symmetry implies \[
 \max_i M^{-1}\sum_{v:i\in\Lambda_v} s_v(s_v-1)t_v=O(L/m),
 \qquad
 \max_i M^{-1}\sum_{v:i\in\Lambda_v}s_v=O(1/m).
\] All such bounds are uniform over compatible typical star tapes for large \(n\) at fixed \(k,d\).

In particular the expected number of residual edges is \(O(M/m)\), and the fraction of vertices on such edges is \(O(L/m^2)\) whp. For concentration one may expose a uniform matching by a random permutation: a transposition changes only two edges. For longer paths put \[
 A_{vw}=\frac{s_w(s_w-1)}M\,\mathbf1_{\{\Lambda_v\cap\Lambda_w\ne\varnothing\}} .
\] Then \(At\le\rho t\) coordinatewise with \(\rho=O(L/m)\). The expected number of residual \(j\)-cycles is at most \(C^j\operatorname{tr}(A^j)/(2j)\), including \(j=1,2\). Indeed prescribe the ordered ports at each distinct vertex and use \(\prod_{i=1}^j(M-2i+1)\ge(M/C)^j\) for \(j\le M/2\) by the geometric mean of the full odd product; longer cycles cannot occur. Because \(A\) has at most \(2^k\) distinct row types, the trace is at most \(2^k\rho^j\). Thus for large fixed \(k\) the probability of any residual cycle above length \(J\) vanishes as \(J\to\infty\) uniformly for large \(n\). The same path count, without closing the last edge, bounds the probability that a fixed soft vertex starts a simple residual path of length \(j\) by \(C_{k,d}(C\rho)^{j-1}\). Here the first choice costs \(s_v\) and the last step uses \(\sum s_w/M=1\).

We can therefore impose with probability loss \(o_n(1)\) under the planted law the following property whenever the residual graph is acyclic: there are at least \[
 \exp\left[n\left(\frac{\log2}{2m}-O(L/m^2)-o_n(1)\right)\right] \tag{6}
\] proper extensions balanced within \(o(n)\) of \(n/k\) in every colour. For a detailed justification, choose a uniform proper list-colouring independently in each residual tree. Isolated soft vertices alone give the lower bound (6) on the total count. For components up to any fixed size, the expected colour proportions from these random choices converge in probability to colour-symmetric numbers. To see this, explore the bounded neighbourhoods of one and two random roots: conditional on typical star counts the successive partners are uniform among remaining self ports, the empirical law over those ports tends to the colour-symmetric law, and the chance of any collision in boundedly many draws is \(O_{k,d}(1/n)\). This gives the first and second moments of each such bounded local statistic, including the uniform colouring expectation on a component of bounded size. The discarded vertex mass tends to zero as the size cutoff increases, by the path estimate and bounded degree. Hard vertex counts are symmetric to \(o(n)\) already. Finally the independent colouring choices on bounded components concentrate by the sum of their variances; larger ones can again be discarded at negligible cost. Choosing a slowly growing cutoff and shrinking imbalance tolerance proves that with high probability on the forest event at least half the extensions are balanced as claimed. These estimates can be applied unconditionally to the bounded tree-component statistics, so no conditioning on an event of unknown probability is required.

\subsection*{5. No positive-density near changes under planting}\label{aux2-no-positive-density-near-changes-under-planting}

There is an absolute \(\delta_0>0\) with the following property whp under the planted law. If \(S\) consists of hard vertices, has at most \(\delta_0 n/k\) vertices in each hard colour, and for every \(v\in S\) some other colour has \textbf{all} its incoming support at \(v\) from \(S\), then \(|S|=o(n)\). Here the support means ports with that incoming hard colour; at a hard vertex this set is nonempty for each other colour.

We prove the assertion by an exponential bound for \(s=|S|\ge\epsilon n\) for every fixed \(\epsilon>0\). Use iid stars, restricting to typical counts when estimating the matchings, and allow a factor \(e^{o(n)}\) by (5). For given \(S\) prescribe its colours \(a(v)\), and for each vertex choose a witness colour \(b(v)\ne a(v)\). Write \(s_a=\#\{v\in S:a(v)=a\}\) and \(\rho_a=ks_a/n\). All non-self matching classes we need have at least \(cLn/k\) sockets, by (3). Consequently specifying \(h\) disjoint matches costs at most \((Ck/(Ln))^h\), using \((M)_r\ge(M/e)^r\) in each bijection, even when it is almost exhausted.

At \(v\) designate exactly \(t_v\ge1\) incoming positions of colour \(b(v)\). We call these selected. If \(t_v=1\) this port sends \(*\), so its opposite cannot be selected (all selections need a hard input). If \(t_v\ge2\) every selected port sends \(a(v)\). A match selected at both ends must thus join the two groups \(S_{ab}=\{v:a(v)=a,b(v)=b\}\) and \(S_{ba}\). Call these matches double; each remaining selection must find a nonselected port at a vertex of \(S_{b(v)}\).

For fixed specified selected positions, their required labels and \(u'_v\) additionally prescribed opposite nonselected labels at \(v\), the iid-star probability is bounded by \[
 \frac C{k m^2}(C/m)^{t_v+u'_v}. \tag{7}
\] Indeed the probability of the hard centre is at most \(C/k\); condition the inputs to avoid \(a(v)\), then condition all other colours to occur. The latter costs at most a constant factor. Before this second conditioning, prescribing the displayed positions costs \((C/m)^{t_v+u'_v}\); requiring the other positions to avoid \(b(v)\) costs at most \(C m^{-2}\exp(O((t_v+u'_v)/m))\), absorbed by the constants. Every nonselected opposite endpoint requires a specified incoming label (possibly \(*\)). We may discard any further restrictions on its outgoing label for an upper bound.

A non-double selection has at most \(d s_{b(v)}\) endpoint choices, each paying an opposite prescribed label in (7) and a matching probability, hence costs at most \(C\rho_{b(v)}\) beyond the sender's selected slot. The slot count with its own label costs \(Cd/m\le C L\). For each double match the analogous two-slot cost including its pairing is at most \(\lambda=C L k/n\). More explicitly sum over the multigraph of doubles on \(S\): for edge multiplicities \(n_{vw}\) the slot assignments at the vertices contribute at most \(\prod_v d^{t_v}/(\prod_{v<w}n_{vw}!\prod_v u_v!)\), where \(u_v\) is the number of non-double selections at \(v\). This is obtained by assigning ordered distinct slots to each incidence, then forgetting the order of parallel edges and of free selections. Opposite nonselected slots may be overcounted by allowing all choices, but (7) is used only for valid disjoint specifications.

If the double degree of \(v\) is zero or one, we must have at least one non-double selection there. Summing \(u_v\) thus costs at most \[
 \exp(C L\rho_{b(v)})\,
 [\min(1,C L\rho_{b(v)})]^{\mathbf1_{\{\deg_{\rm double}(v)\le1\}}}.
\] It remains to sum \(\prod\lambda^{n_{vw}}/n_{vw}!\) times these small-degree factors. Do this separately on each complete bipartite graph \(S_{ab}\times S_{ba}\) by independent Poisson multiplicities of mean \(\lambda\), paying \(\exp(\lambda|S_{ab}||S_{ba}|)\). Within one side the incident degrees are independent and have means at most \(C L\rho_b\) (or \(C L\rho_a\) on the other side). Apply Cauchy to separate the two sides. The expected square of each small-degree factor is at most \((C'L\rho_b)^2\), since the chance of degree at least two is at most the square of the mean. Thus after taking square roots the bound costs \(C'L\rho_{b(v)}\) \textbf{per vertex}. All exponential prefactors together are bounded by \(m^{C\delta_0 s}\).

For each colour assignment sum the witness choices using \(\sum_b\rho_b=ks/n\). Then sum the colour assignments and the sets. Combining with (7), the probability at size \(s\) is at most \[
 e^{o(n)}\binom ns k^s
 \left[\frac{C}{km^2}\,m^{C\delta_0}L\,\frac{ks}{n}\right]^s
 \le e^{o(n)}[C' L m^{-1+C\delta_0}]^s. \tag{8}
\] Choose \(\delta_0\) sufficiently small and \(m\) large. This is exponentially small uniformly for \(s\ge\epsilon n\), proving the assertion by a diagonal choice of a deterministic \(o(n)\) bound. The argument did not assume independence of the two ends of an internal edge.

\subsection*{6. Transferring the intermediate region to ordinary colourings}\label{aux2-transferring-the-intermediate-region-to-ordinary-colourings}

Impose the good properties of §§4--5 and the residual forest condition on the observable. If balanced extensions of two counted assignments agree up to a permutation with at most \(\delta_0 n/(3k)\) exceptions in each colour of the first, then each hard colour of the first assignment has at most \(\delta_0 n/k\) hard vertices either changed or made soft by the second. Indeed even soft vertices of a given extension colour in the second number only \((\alpha_0+o_n(1))n/k\) by the fixed hard counts and balance. Call the union of changed or demoted hard vertices \(S\). For each \(v\in S\) some colour different from its first hard colour must be absent among the unchanged hard neighbours: if now hard use the new colour, and if now soft use a different colour in its list. An unchanged hard neighbour of this colour could not be adjacent to the new hard colour, and would have forbidden it to a new soft vertex. Consequently every first incoming support of this colour at \(v\) comes from \(S\). By §5, \(|S|=o(n)\). Since the total hard counts agree up to \(o(n)\), the entire second hard assignment has only \(e^{o(n)}\) possibilities, and the same holds for warnings by the short-cycle property of §4. This includes the finitely many permutations. The contribution of such pairs to the second moment is at most \(e^{n\Sigma+o(n)}=o(e^{2n\Sigma})\) since \(\Sigma>0\).

For the rest we prove a uniform ordinary-colouring gap. Consider balanced proper extensions; limiting overlap matrices \(X\) are again doubly stochastic after multiplying the vertex proportions by \(k\). If some entry exceeds a fixed positive constant \(\eta'\) but the overlap is not within \(\delta_0/4\) of a permutation in \textbf{every row} (one entry \(\ge1-\delta_0/4\) per row), then the ordinary second moment rate above \(2s_*\), \(s_*=\log k+(d/2)\log(m/k)\), is at most \(-.39/k\) for large \(k\). To see this use the ordinary-pair bound derived in \hyperref[proof-at-and-away-from-the-exceptional-degree]{the main text, §2}, so the upper bound is the mean of the row values \[
 G_0(v)=-D(v\|U_k)+\tfrac d2\sum_j v_j\log[k(m-1+v_j)/m^2]
\] or the mean over columns. We derive the estimates as follows.

\begin{itemize}
\tightlist
\item
  For \(\max v\le1/3\), \(G_0\le -L\|v-U_k\|^2\) and \(G_0\le-.45k\sum_j(1/k-v_j)_+^2\). Indeed the entrywise divergence divided by squared deviation decreases, and has values \(3\log k+O(1)\) at \(1/3\) and \(k/2\) at \(1/k\). The cost of the other term by \(\log(1+t)\le t\) is at most \(dk/(2m^2)\) times squared deviation. Similarly a maximum in any fixed compact subinterval of \((0,1)\) gives \(G_0\le-c L\) for a constant depending on that interval, by the same ratio at its upper endpoint.
\item
  For maximum \(1-u\ge1/3\) let \(w\) be the normalized remainder. For \(u=0\) all remainder terms are zero. Replacing \(w\) by \(U_m\) increases entropy by \(uD(w\|U_m)\). The second derivative of \(t\mapsto (d/2)t\log[k(m-1+t)/m^2]\) is at most \(d/(m-1)\). The first-order terms cancel at the uniform vector, so the loss in the logarithmic term is at most
  \[
    \frac{du^2}{2(m-1)}\|w-U_m\|_2^2\le(2/3+o(1))uD(w\|U_m).
  \]
  Here the scalar divergence divided by squared deviation is decreasing and at one is at least \(L-1\). Use \(u\le2/3\). On the equalized vector, bound the entropy by \(u[1+\log(m/u)]\) and use \(\log(1-t)\le-t\) with \(d/(2m)\ge L\). The equal-remainder upper bound is \(-s_*+u[1-\log(mu)+(1+1/m)u L]\), and \(s_*=1/(2m)+O(L/m^2)\). Thus for some absolute \(c>0\), \[
   G_0\le .51/m-c uD(w\|U_m)-u\,\mathbf1_{\{mu>16\}}.
  \] For \(mu\le16\) use \(\max_{y\ge0}y(1-\log y)=1\); above this range the bracket plus one is negative by convexity and the two endpoints.
\end{itemize}

If any entry is in \([\min(\eta',1/3),1-\delta_0/4]\) and the maximum of its line is also in a compact subinterval of \((0,1)\) the \(-cL\) bound suffices, since positive gains from all other lines sum to at most \(.51 k/m\). In general choose a fixed \(\delta_1<\min(\eta',\delta_0/4,1/3)\). We may therefore assume every line either has a maximum above \(1-\delta_1\) or has all entries below \(\min(\eta',1/3)\), and at least one line of each kind exists. Let \(h\) be the number of large rows, equal to the number of large columns; the maxima form a partial permutation.

A \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/shared/overlap.md}{single-orientation proof} gives the stronger gap \(.4/k\) with smaller fixed line cutoffs. We give the two-orientation argument here as well.

Suppose the asserted gap fails. Row and column sums of \(G_0\) must then each exceed \(-.39\). Apply the small-line bound at the \(h\) intersections with large lines of the other orientation, using \((1/k-z)_+^2\ge k^{-2}-2z/k\). For example the small columns cost at most \(-.45h(k-h)/k+.9\sum_{\rm large\ rows}u\). Summing both orientations and charging \(mu>16\) by its own negative term gives \[
 -.78< 2(.51+.9\cdot16)h/m-.90 h(k-h)/k .
\] It follows that \(k-h=O(1)\): if \(h\le k/2\) the inequality first gives \(h=O(1)\) and then fails even at \(h=1\); otherwise divide by \(h/k\). From the separate upper bounds we also have \(\sum_{\rm large}u+\sum_{\rm large}uD(w\|U_m)=O(1)\). The total mass sent from large rows to the bounded set of small columns is \(o(1)\): test \(D(w\|U_m)\) by \((L/2)\) times the indicator of this set. A remaining small column must therefore place nearly unit mass in the bounded set of small rows, contradicting the \(-L\|v-U_k\|^2\) bound. This proves the gap. Vanishing errors in balance at fixed \(k\) do not change the limiting bound by compactness of the ordinary type formula.

If the pair of warnings violates the hard-overlap cutoff in (4), every pair of its extensions has an entry of \(X\) at least \(\eta/2\) for large \(k\). Unless already counted by the near-change argument, all these extensions fall into the ordinary gap, using the slack between \(\delta_0/4\) and \(\delta_0/3\). By §4 each pair has at least the square of (6) many such extensions and any given extension pair has at most \(e^{o(n)}\) preimages. Their expected contribution is at most \[
 \exp\{n[2s_*-.39/k-(\log2)/m+O(L/m^2)+o_n(1)]\}.
\] In the narrower window of this chapter this is exponentially small even absolutely since \(2s_*=1/m+O(L/m^2)\) and \(1-\log2<.39\). For the wider range at \(a(k)\), §2 of the main text compares the exponent directly to \(2\Sigma\), which suffices. Thus only (4) remains for the global second moment.

\subsection*{7. The forest condition in the cycle calculation}\label{aux2-the-forest-condition-in-the-cycle-calculation}

Write \(b_j\) for the part of the length-\(j\) trace \(a_j\) in §3 where the designated cycle lies entirely in the residual graph. This is a finite nonnegative weighted sum over designated stars. In the planted first-moment graph the ordinary and residual cycle counts converge jointly for fixed lengths by the factorial-moment argument in Marked Pairings §5: the residual cycles and their complements have independent Poisson limits with means \(\lambda_j b_j\) and \(\lambda_j(a_j-b_j)\). For the two-replica \textbf{low} contribution before the forest restriction, the product trace gives the analogous splitting by the two residual membership bits. In particular the mean for a cycle forbidden by at least one replica is \(\lambda_j[2a_j b_j-b_j^2]\). Overlapping prescriptions are negligible as before. The tail bound of §4 gives \(\sum\lambda_j b_j<\infty\); also \(a_j\) is bounded in \(j\) at fixed \(k,d\) by the spectral bound.

Let \(Y\) be the actual count, with good restrictions and the forest condition. The remaining good restrictions fail with probability \(o_n(1)\) under planting, so by §4 and then §3, \[
 e^{-n\Sigma}\mathbb E Y\ \longrightarrow\
 C_1\exp[-\sum_{j\ge1}\lambda_j b_j].
\] The ordinary cycle counts under \(Y\)-bias converge to independent Poisson variables of means \(\lambda_j(a_j-b_j)\), first enforcing absence of residual cycles through a finite cutoff, then using the same first-moment tail estimate. In the second moment use §6 for non-low pairs, and on the low part impose the forest restriction only through any fixed length before passing to the limit. This gives \[
 \limsup_n e^{-2n\Sigma}\mathbb E Y^2
 \le C_2\exp[-\sum_{j\ge1}\lambda_j(2a_j b_j-b_j^2)].
\] Consequently the second-moment ratio has limsup at most \(\exp[\sum_{j\ge1}\lambda_j(a_j-b_j-1)^2]\) by determinant cancellation. Equality follows also from the matching lower bound by finite Poisson likelihood projection. The series converges by §3 and the residual tail. For \(j\ge2\), \(a_j-b_j>0\): choose a proper hard colouring of the cycle and supply each other colour at least twice at each vertex using the remaining sockets. This works for all large \(k\) including a double edge. Loops are excluded by the forest condition. The same likelihood truncation as in Marked Pairings §5 proves \(Y>0\) whp on conditioning the pairing to be simple, and every counted assignment extends. This completes the reduction. \(\square\)

\textbf{Boundary of the result.} Equation (4) is still required. Neither the large-overlap pruning nor the arithmetic exclusion implies it. This reduction is intended to isolate a precise central entropy estimate without a need to solve a global variational problem on arbitrary warning assignments.

\clearpage
\phantomsection\hypertarget{proof3}{}
\addcontentsline{toc}{section}{Warning II. The low-overlap information inequality}
\markright{\small\sffamily\color{linkink}Warning II / Information at low overlap}
\kicker{PROOF SUPPLEMENT}
\section*{Warning II. The low-overlap information inequality}\label{aux3-warning-ii.-the-low-overlap-information-inequality}

\emph{Range.} This chapter starts in the narrower window. For the full candidate range see the estimates after (6) in \hyperref[proof-at-and-away-from-the-exceptional-degree]{§2 of the main text}.

We prove \hyperlink{proof2}{Warning I, (4)}. Together with its reduction and \hyperlink{proof1}{Marked Pairings}, this gives the exact sign test at every sufficiently large fixed colour number in the critical regular-degree range. The main device here is a \emph{directional} square-root test: on a hard-to-soft pair move most of the testing power to the hard row. Product reversal keeps the entropy identity, while the low-frequency soft row can no longer save its cost by forcing the disappearance of a designated colour.

\subsection*{1. Notation and claim}\label{aux3-notation-and-claim}

Use the parameters of Warning I: \(m=k-1\), \(L=\log m\), \(d=(2k-1)\log k-1+O(L/m)\) integer, and the planted one-star law \(\pi\) there. Thus a star is a valid sequence of \(d\) incoming messages, its centre is its unique missing colour or \(*\) if it misses at least two, and the port output is the centre after omitting that position. A port can differ from the centre only in a hard coordinate and only when its incoming letter is the sole occurrence of an alternative colour.

Take two replicas. A label \(a=(a_1,a_2)\) lies in \(\mathcal C^2\) with \(\mathcal C=[k]\cup\{*\}\). Call it hard if both coordinates are colours and soft otherwise. Let \(s(a)\) count the stars (wildcard symbols) in it. Write \(a\sim b\) for compatibility (no equal hard colour at a corresponding coordinate), \(\vartheta^{(2)}=\vartheta\otimes\vartheta\) and \[
 l_a=(1-p)^{2-s(a)},\quad
 P^0_a(b)=\mathbf1_{a\sim b}\vartheta^{(2)}_b/l_a,\qquad
 \mu_a=\vartheta^{(2)}_a l_a/q^2 .
\] Here \(\vartheta,p,q\) are as in Warning I. At a uniform port the two-replica planted edge table is \(H^\circ_{ab}=\mu_a P^0_a(b)=H^\circ_{ba}\), with output \(a\) and input \(b\). The planted law of the two centres is denoted \(\mu^0\). Every entry of \(\mu,\mu^0\) lies between two absolute positive constants times \(m^{-2}\), by Warning I (1)--(3) and the corresponding estimates for \(d\) inputs. Each replica's wildcard frequency, at either centres or ports, is \((1+O(L/m))/(2m)\).

Let \(\nu\) be a joint law of two stars with both marginals exactly \(\pi\), and let its port table \(H_{ab}=r_a h_a(b)\) be symmetric. Write \(r^0\) for the centre law. Set \[
 D_0=D(r^0\|\mu^0),\qquad D_1=D(r\|\mu),\qquad
 D_s=D(\nu\|\pi^{\otimes2}),\qquad
 \mathcal F=\tfrac d2D(H\|H^\circ)-D_s .
\] We prove that for a sufficiently small \textbf{fixed} \(\eta>0\), for all large \(m\), \[
 \max_{a\ {\rm hard}}r^0_a\le\eta/m,\quad \mathcal F\ge0
       \quad\Longrightarrow\quad \nu=\pi^{\otimes2}. \tag{1}
\] All limits below are at fixed constants; in particular the implied constants in \(o(1)\) estimates may depend on our fixed gauge. The interior of a simplex is never assumed.

Put \[
 z_b=r_b/\mu_b,\qquad W_a(b)=P^0_a(b)z_b,\qquad
 e_a=\sum_b(\sqrt{h_a(b)}-\sqrt{W_a(b)})^2,\qquad
 E=\sum_a r_a e_a .
\] The \(W_a\) need not be probability vectors. Their masses are \(1+O(1/m)\) uniformly, because \[
 W_a(b)=\mathbf1_{a\sim b}\frac{q^2 r_b}{l_a l_b}. \tag{2}
\] In particular \(r_a W_a(b)\) is symmetric. For \(r_a=0\) use any \(h_a\) on the allowed support, for instance normalized \(W_a\). The one-coordinate margins of \(r\) and \(\mu\) agree, as do those of \(r^0\) and \(\mu^0\). Also \(r_a\le r^0_a\) on hard labels.

\subsection*{2. Port deviations and centre deviations}\label{aux3-port-deviations-and-centre-deviations}

We first give three uniform estimates, with absolute constants, under (1). Put \(\delta_b=r_b-\mu_b\). Then \[
 D_1\le C(D_0+E),\qquad
 \sum_b\delta_b^2\le\frac{C}{m L}D_1,\qquad
 \sum_{b\ {\rm hard}}\delta_b^2\le\frac{C\eta}{m L}D_1 . \tag{3}
\] In the last inequality the constant is independent of \(\eta\) for sufficiently large \(m\) depending on \(\eta\). The two squared bounds follow from the decreasing ratio \((u\log(u/v)-u+v)/(u-v)^2=\int_0^1(1-t)/(v+t(u-v))\,dt\), using \(v=\Theta(m^{-2})\) and \(u\le C/m\) or \(u\le\eta/m\).

Another useful estimate is \[
 \left|\sum_a r_a\sum_b W_a(b)-1\right|
 \le C\left[\sum_{a\ {\rm hard}}\delta_a^2+
              m^{-1}\sum_a\delta_a^2\right]. \tag{4}
\] The linear terms vanish by normalization of the planted table. The quadratic term is the pairing of \(\delta\) with itself against the tensor square of \(J_{ij}=q\,\mathbf1_{i\sim j}/[(1-p\mathbf1_{i\ne *})(1-p\mathbf1_{j\ne *})]\). Using zero row and column sums of \(\delta\), subtract the all-ones matrix in each tensor factor. The remaining single factor equals a bounded multiple of the hard diagonal plus a matrix of entries \(O(1/m)\), but more precisely it is \[
 -\frac{q}{(1-p)^2}\operatorname{diag}(\mathbf1_{i\ne *})
       +q vv^\top,\qquad v_i=(1-p\mathbf1_{i\ne *})^{-1}-1
\] up to matrices of the form \(a\mathbf1^\top+\mathbf1 b^\top\), which also vanish in this pairing. Since \(\|v\|^2=O(1/m)\), (4) follows.

To prove the first part of (3), we record the exact effect of a singleton. Let \(J\) count, in a single star, the ports whose output is not the centre. At a soft centre \(J=0\). At a hard one its expectation and second moment are \(O(L/m)\), and \(\mathbb E[J^2\mathbf1_{\{J>4\}}]=O((L/m)^3)\). For a fixed number \(r\) of distinct alternative colours, the chance they all occur exactly once, given the hard centre, is at most \(C_r (d/m)^r m^{-2r}\): prescribe the positions and avoid those colours elsewhere, under the law avoiding the centre and conditioned on supplying all alternatives (an event of probability \(1-O(1/m)\)). Sum over the colours and use the first three factorial moments. These bounds hold in each marginal of \(\nu\).

At a pair of stars \(\omega\), let \(Q_a(\omega)\) be its fraction of ports with output \(a\), and \(Z_a=Q_a-\mathbf1_{\{\text{centre}=a\}}\). At most four \(Z_a\) can be nonzero and \(|Z_a|\le(J_1+J_2)/d\). We claim \[
 \sum_a\left[\delta_a-(r^0_a-\mu^0_a)\right]^2
 \le \frac{C}{m d^2}D_s .\tag{5}
\] In fact for \(a\ne(*,*)\) the event \(Z_a\ne0\) requires at least one prescribed hard centre colour. Its probability is \(O(1/m)\) under both laws. The second moment of \(Z_a\) is therefore \(O(1/(m d^2))\), by clipping the two \(J\)'s at four and using their tails. The same holds for \(a=(*,*)\) on the event at least one actual centre is soft. Factor the difference of the two laws into the difference and sum of their square roots, then use Cauchy on the support of \(Z_a\); the sum of the restricted squared Hellinger distances is at most \(4D_s\).

For \(a=(*,*)\) with both centres hard, a nonzero value requires \(J_1,J_2>0\). Under the product law the restricted second moment is \(O((L/m)^2/d^2)\) by independence. On the set \(\nu/\pi^{\otimes2}\le\sqrt m\) this is sufficient by the same Cauchy argument. On the complementary set \(\nu\) has mass \(O(D_s/L)\), by the nonnegative scalar entropy integrand. There use Cauchy under \(\nu\) and the unrestricted bound \(\mathbb E_\nu Z_a^2=O(L/(m d^2))\). This proves (5).

For the entropy of the port table, write \[
 D(H\|H^\circ)=2D_1+\sum_{ab}H_{ab}\log\frac{h_a(b)}{W_a(b)}.
\] On its positive support \(h_a(b)/W_a(b)\le C/\max(r_a,r_b)\) by symmetry and (2). The scalar entropy \(u\log(u/v)-u+v\) is at most \(C(1+\log_+(u/v))(\sqrt u-\sqrt v)^2\). Thus, using (4), for any fixed sufficiently large integer \(A\), say \(A=20\), \[
 D(H\|H^\circ)\le C D_1+C L E+O(m^{2-A} L)
\] with the last term only if a row of mass \(<m^{-A}\) exists. Indeed sum \(r_a\log(C/r_a)\) over such rows and use (2) for their reference masses. If such a row exists, \(D_0\ge c/m^2\): on every label the centre mass is at most twice the port mass by deterministic retention (§4 below), whereas the reference centre mass is bounded below by a constant times \(m^{-2}\). Hence the tail is \(o(D_0/d)\).

Finally \(D_1\le C D_0+C m^2\sum_a[\delta_a-(r^0_a-\mu^0_a)]^2\). This follows entrywise from comparability of \(\mu,\mu^0\): the function \(F(t)=(1+t)\log(1+t)-t\) on \([-1,\infty)\) satisfies \(F(u)\le C F(v)+C|u-\lambda v|^2\) for any \(\lambda\) bounded above and below by fixed positive constants (split according as \(|u|\) is at most twice the upper bound times \(|v|\) or not, and use \(F(t)\le t^2\)). Apply (5) and \(D_s\le(d/2)D(H\|H^\circ)\). The resulting coefficient of \(D_1\) is \(O(m/d)=o(1)\), and that of \(E\) is \(O(mL/d)=O(1)\). This proves (3).

\subsection*{3. A capped directional test}\label{aux3-a-capped-directional-test}

For a given pair of words, a particular soft output may occur at just one site, where a singleton is deleted. Bounding a whole-word frequency therefore does not by itself bound the corresponding conditional input frequency on a soft row. We cap the two entries together and preserve their product. Sections 4--5 give the local estimates for identical sockets. Their counterparts with nonidentical sockets appear in \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/er/attachments/ER-BUDGET.md}{ER V} and \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/er/attachments/ER-PINS.md}{ER VI}. All estimates used here are given below.

Average the coupling over simultaneous permutations of the \(d\) sites. This preserves both one-word laws, the centre masses, and the uniform-port table. It weakly decreases \(D_s\) by convexity. Thus we may use a common incidence table \(H\) in every slot. If the conclusion holds for the averaged law then \(H=H^\circ\), and the original feasibility inequality gives \(D_s=0\) for the original law as well.

Each incidence sum now has \(d\) identical terms. We count each edge once and use the total cost \(\mathcal D=D_0+dE/2\). Write \(J_{ab}=\mathbf1_{a\sim b}q^2/(l_a l_b)\), so \(W_a(b)=J_{ab}r_b\). For \(W_a(b)>0\) and positive row masses the ratio \(x=h_a(b)/W_a(b)=H_{ab}/(J_{ab}r_ar_b)\) is symmetric. Use the following four cases, with \(0<\kappa<1/10\) fixed: \[
 \frac{M_a(b)}{W_a(b)}
 =
 \begin{cases}
 (1-\kappa)\sqrt{x}+\kappa(1+x)/2 & a,b\text{ hard},\\
 f_\kappa(x) & a\text{ soft},\ b\text{ hard},\\
 x/f_\kappa(x) & a\text{ hard},\ b\text{ soft},\\
 \sqrt{x} & a,b\text{ soft, before capping},
 \end{cases}
 \qquad f_\kappa(x)=1+\kappa(x-1)/(x+1).
 \tag{6}
\] Set zero on zero \(W\) and use \(M=W\) on zero rows. For a soft--soft pair on positive rows, cap either entry at \(P_*/m\), \(P_*=L^{10}\), and increase the opposite one to preserve the product. Indeed \[
 M_a(b)M_b(a)=J_{ab}H_{ab}=O(m^{-2})
\] before capping, because \(H_{ab}\) is bounded by the one-replica probability of the specified input and output at a uniform site. The latter is the corresponding entry of the planted one-copy edge table, hence \(O(m^{-2})\). Both entries cannot exceed the cap. Finally set \(M_a=W_a\) on rows with \(r_a<m^{-40}\).

Put \(M_a^+=\sum_b M_a(b)\) and \(g_a=M_a/M_a^+\). The two opposite multipliers before the tiny-row replacement have product at least \(x\) and sum at most \(1+x-c_\kappa(\sqrt x-1)^2\). For mixed pairs subtract \(f_\kappa(x)+x/f_\kappa(x)\) from \(1+x\). The result is \(\kappa(x-1)^2[1-\kappa/(1+x)]/[(1+x)f_\kappa(x)]\). For equal types use the arithmetic-geometric mean inequality. In the capped case activation forces \(x\gtrsim P_*^2\), and the increased entry is \(J_{ab}H_{ab}m/P_*\lesssim h_b(a)/P_*\) when the cut is on \(a\). These facts also give \(|\sqrt{M_a(b)}-\sqrt{W_a(b)}|\lesssim|\sqrt{h_a(b)}-\sqrt{W_a(b)}|\). All row masses are bounded above and below by fixed positive constants. For the lower bound use the hard targets, whose \(W\) mass is \(1-O(1/m)\), and the floor in the first two lines of (6). The upper bound uses \(M\lesssim W+h\). The replacements cost \(o(D_0)\) even after multiplying by \(d\), by the tiny-row argument of §2 with exponent \(40\).

For the independent reference law write \[
 G_a(z)=\mathbb E_{\pi^{\otimes2}}\left[
 \prod_{i=1}^d\frac{P^0_{X_i}(Y_i)+z(g_{X_i}(Y_i)-P^0_{X_i}(Y_i))}
                       {P^0_{X_i}(Y_i)}
 \ \middle|\ \text{centre pair }a\right].
\] Here \(X_i,Y_i\) are the actual output and input pairs, including all changes of the output on omission. On positive actual support the test is positive. The conditional Gibbs inequality and the product rule above give \[
 0\le\mathcal F\le
 -D_0+d\sum_a r_a\log M_a^+
       +\sum_a r^0_a\log G_a(1)+o(D_0).
\] Only centres of positive actual mass contribute. Apply \(\log z\le z-1\) and sum the two multiplier bounds with weights \(J_{ab}r_ar_b\). The resulting mass term is bounded using (3)--(4), since \(d\,|\sum_a r_a\sum_b W_a(b)-1|\lesssim(\eta+1/m)(D_0+E)\). Thus, with absolute \(C\) and some \(c_\kappa>0\), \[
 0\le -(1-C\eta)D_0-c_\kappa dE
             +\sum_a r^0_a\log G_a(1)+o(\mathcal D).
 \tag{7}
\]

\subsection*{4. Verifying the inputs to the local word calculation}\label{aux3-verifying-the-inputs-to-the-local-word-calculation}

We need three bounds on the centre masses, the row errors and the probability of an individual letter.

\begin{itemize}
\item
  In \textbf{every} pair of words, at most \(2k\) sites change at least one output on omission. At all other sites the output equals the centre pair. Consequently \[(1-2k/d)r^0_a\le r_a\quad\text{for every label }a,\] including mixed labels and the double wildcard. For hard labels we additionally have \(r_a\le r^0_a\). For a mixed label the incoming extra mass is \(O(m^{-2})\), since a change in its wildcard coordinate is necessary and the expected fraction of changes in one copy is \(O(m^{-2})\).
\item
  By (3) we have \(S_v=m\sum\delta_b^2\lesssim(D_0+E)/L\), and set \(b_a^2=S_v+e_a\). The \(b_a\) are uniformly bounded since \(\max r_a=O(1/m)\) and the row masses are bounded. Use \(r^0_a\le2r_a\), \(e_a\le3\) and \(\mu^0_a\le2r^0_a+2\operatorname{cost}(r^0_a,\mu^0_a)\) from the scalar Hellinger inequality, with \(\operatorname{cost}(u,v)=u\log(u/v)-u+v\) and zero first term at \(u=0\). They give \[\sum r^0_a e_a\le2E,\qquad \sum(\mu^0_a+r^0_a)e_a\le6E+6D_0.\] In particular the soft sum of \(r^0_a b_a^2\) is \(O(S_v/m+E)\). See \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/regular/attachments/WEIGHTS.md}{the all-label estimate}.
\item
  On a hard source row with \(r_a\ge m^{-40}\), any slot giving \(a\) requires centre pair \(a\). The number of occurrences of a given input letter in either word exceeds \(C d/m\) with probability at most \(m^{-45}\) for a sufficiently large absolute \(C\), by a binomial tail divided by the one-word validity probability. Hence each input marginal of \(h_a\) is at most \((C d\, r^0_a/m+d m^{-45})/(d r_a)=O(1/m)\). On a soft source row, hard targets contribute at most \((1+\kappa)W\), and for each fixed hard letter only one further mixed target is possible, capped at \(P_*/m\). The tiny-row replacement also meets the required bound. Thus the hard-letter caps hold. For wildcard perturbations on soft rows the uncapped square-root differences have absolute sum \(O(\sqrt{e_a/m})\) by Cauchy; increased entries add at most \(C e_a/P_*\) by the activation bound. 
\end{itemize}

\subsection*{5. The conditional product for identical sockets}\label{reg-local-word-proof}

Our goal is to prove the estimate
\[
 \sum_a r^0_a\log G_a(1)\le D_0/8+o(\mathcal D).
 \tag{8}
\]
Write \(\mathcal D=D_0+dE/2\),
\(v_a=g_a-P^0_a\), \(b_a^2=m\|\delta\|_2^2+e_a\), and let
\(\preceq\) allow fixed powers of \(1+L\) in addition to a constant.
All estimates are uniform over the couplings under consideration.
A superscript in parentheses denotes a one-coordinate marginal.

\paragraph{Row bounds.}
The estimates in \S4 give
\[
 m\left(\sum_{t,u\in[k]}v_a(t,u)^2+
  \sum_{i=1,2}\sum_{t\in[k]}v_a^{(i)}(t)^2\right)\lesssim L^{10} b_a^2 .
\]
Indeed \(W_a-P^0_a=J_{a\cdot}\delta\) entrywise. For a first marginal the zero row sums leave only the excluded entry
\(\delta(t,a_2)\) if \(a_2\ne *\), and a correction \(O(|\delta(t,*)|/m)\).
Using both zero sums bounds the normalization error by \(C\|\delta\|_2\).
The squared Hellinger distance from normalized \(W_a\) to \(g_a\) is \(O(e_a)\)
by the square-root estimate in \S3. It decreases on taking marginals, whose
hard entries are \(O(L^{10}/m)\) by \S4. Factoring each difference into
the sum and difference of square roots proves the display. For a wildcard
marginal or cell containing a wildcard the absolute difference is at most
\(C(b_a/\sqrt m+e_a/L^{10})\) by the cap estimate of \S4. In particular
\(\|v_a\|_1\preceq\sqrt m\,b_a\) by Cauchy on the hard cells and subtraction
from the marginal sums.

Fix \(\epsilon=10^{-6}\). Call a row regular if all compatible hard
marginals of \(g_a\) are at least \((1-\epsilon)/m\) and all hard pairs have mass
at most \(\epsilon/(1000m)\). These inequalities then hold on the whole
segment \(g_a(z)=P^0_a+zv_a\). For hard source rows, normalized \(W_a\) loses
at most one hard cell of mass \(\eta/m\) in each compatible marginal,
apart from \(O(m^{-2})\) errors, and its hard cells are at most
\((1+O(1/m))\eta/m\). Here we used \(r_b\le r_b^0\) for hard \(b\).
The hard-source marginal cap \(O(1/m)\) and the squared Hellinger estimate
therefore imply regularity for \(e_a\le c_*/m\), and at most \(Cm e_a\)
compatible hard marginals below \(.9/m\) in any hard row. Take \(\eta,c_*\)
sufficiently small.

On a soft source row, hard targets have multipliers in \(1\pm\kappa\).
The remaining mass is \(O(m^{-1/2}+L^{-10})\) by Cauchy and the cap.
Hence for arbitrarily small fixed \(\gamma>0\), taking \(\kappa,\eta\)
sufficiently small, compatible hard letters satisfy
\[
 mg_a^{(1)}(t)\ge1-\gamma-mr_{(t,*)},\qquad
 mg_a^{(2)}(u)\ge1-\gamma-mr_{(*,u)},\qquad
 mg_a(t,u)\le\gamma .
\]
If every mixed centre mass is at most \(\theta/m\), for fixed sufficiently
small \(\theta\), all soft rows are regular by \S4. Otherwise
\(D_0\ge c_\theta L/m\) by the entropy of the single offending cell.

\paragraph{Expansion on regular rows.}
For the centre pair \(a\) let \(s=s(a)\). First condition each hard coordinate
to avoid its centre colour. It must supply all alternatives, an event of
probability \(1-O(1/m)\). Each soft coordinate must miss at least two colours,
an event of probability \(\Theta(m^{-2})\). The conditioning thus contributes
a factor \(O(m^{2s})\).
Write \(a^I\) for replacing the hard coordinates in \(I\) by wildcards.
If precisely the coordinates in \(I\) have singleton input letters at
a site, its weight after cancellation is
\((l_{a^I}/l_a)g_{a^I}(z)(b)\) on the allowed input \(b\). By Boolean
inversion the unrestricted weight is \(g_a(z)(b)\), and requiring the
coordinates of a nonempty \(J\) to be singletons at this site contributes
\[
 zD_J(b)=z\sum_{I\subseteq J}(-1)^{|J|-|I|}
                     (l_{a^I}/l_a)v_{a^I}(b).
\]
The constant parts cancel since \((l_{a^I}/l_a)P^0_{a^I}=P^0_a\) on
allowed inputs. Expand the all-hit events by inclusion-exclusion and
use \(\mathbf1_{\{M\ge2\}}=\sum_{\ell\ge2}(-1)^\ell(\ell-1)\binom M\ell\)
for the number \(M\) of missing colours in a soft coordinate.

Let \(S_1,S_2\) collect the missing and designated singleton letters
in each coordinate. A singleton is prescribed at one site and excluded
at every other site. Both coordinates can prescribe letters at the same
site. Let \(h\) count distinct prescribed sites and \(r=|S_1|+|S_2|\),
so \(r\ge2s+h\). At a prescribed site take the indicated cell of \(D_J\)
or sum over the other allowed coordinate outside its excluded set.
The remaining sites contribute \(U(z)^{d-h}\), where
\(U(z)=\Pr_{g_a(z)}(b_i\notin S_i,\ i=1,2)\).

Put \(b_{a,j}=\sum_{|I|=j}b_{a^I}\), summing only over hard coordinates,
and \(B_a=b_a+b_{a,1}+m^{-1/2}b_{a,2}\). We claim
\[
 |G_a(1)-1-G'_a(0)|\lesssim
 m^{1/10}\left[(\mathbf1_{\{s>0\}}+m^{-1})b_a^2+
 m^{-1}b_aB_a+m^{-2}B_a^2\right].
\]
For \(1\le r\le128\), after removing at most two further differentiated
sites the unmarked product is bounded by
\[
 e^{h+2}\exp[-d(1-U(z))]\lesssim m^{-2r+4\epsilon r}.
\]
Indeed \(m(1-U)\ge(1-\epsilon)r-\epsilon |S_1||S_2|/1000\).
There are \(O(m^r)\) letter choices. Over uniform distinct choices within
each coordinate, independent between coordinates, the root mean squares
of \(mU'\), \(mD_J\) for a single prescription and \(mD_J\) for a shared one
are respectively \(\preceq b_a,\ \preceq b_a+b_{a,1}\) and
\(\preceq m^{-1/2}(b_a+b_{a,1}+b_{a,2})\). The first two bounds use
the marginal sums with finitely many cell corrections. The third uses
both free indices in the joint squared sum. Use Cauchy for two such
factors and the hard marginal caps for all others. Each placement costs
at most \(d\), cancelling its \(1/m\) up to a logarithm. With \(h=0\)
differentiate twice, with \(h=1\) difference the remaining product once,
and with \(h\ge2\) retain two prescribed factors. The remaining power is
\(m^{2s-r+4\epsilon r}\), giving the claim since \(r\ge2s+h\) and
the empty exclusion with no prescriptions is constant.

For \(r>128\), \(\exp[-d(1-U)]\) equals the probability that a Poisson
sample of mean \(d\) from \(g_a(z)\) misses both sets. For fixed sets,
summing prescriptions and placements costs at most \(P^r\),
\(P=C(1+L)^{12}\), apart from the two selected factors. Indeed for each
first-coordinate singleton sum over possible partners at a shared site
using the hard marginal cap, then treat the remaining second-coordinate
singletons. This allows repeated sites for an upper bound. The
inclusion coefficients and \(e^{h+2}\) fit this bound. For the selected
factors use \(\|v_a\|_1\preceq\sqrt m\,b_a\) and its masked versions.
Even with the placement costs, the choice of two factors and \(m^{2s}\),
this costs at most \(m^{16}(b_a+b_{a,1}+b_{a,2})^2\).
The counts \(M_i\) of missed compatible letters in the sample satisfy
\(\Pr(M_i\ge u)\le(Cm^{-1+2\epsilon})^u\) by Poisson independence
within each coordinate. Cauchy therefore bounds
\(\mathbb E[(1+P)^{M_1+M_2}\mathbf1_{\{\max M_i>64\}}]\)
by \(O(m^{-31})\), sufficient for the claim.

\paragraph{Summation and first derivative.}
Write \(w_a=r_a^0+\mu_a^0\). By \S4,
\(\sum w_ab_a^2\lesssim\mathcal D\) and
\(\sum_{s>0}r_a^0 b_a^2\lesssim\mathcal D/m\).
For one replacement the preimages of a given masked label have total
weight \(O(1/m)\), and for two replacements \(O(1)\). Comparing with
\(\mu_a^0\asymp m^{-2}\) gives \(\sum w_a B_a^2\lesssim m\mathcal D\).
The displayed remainder thus sums against \(r^0\) to \(o(\mathcal D)\)
on regular rows by Cauchy.

For every row direct differentiation at zero gives
\[
 |G'_a(0)|\lesssim (1+L)^6
 \left(b_a/\sqrt m+b_{a,1}/m+b_{a,2}/m^3+e_a/L^{10}\right).
\]
To see this, at an unswitched hard coordinate the remaining sites
supply all alternatives regardless of the input letter. In a soft
coordinate the coefficient distinguishes a wildcard from a hard
letter by \(O(1/m)\), since missing exactly two letters including
a specified one has probability \(O(m^{-3})\) before division by
\(\Theta(m^{-2})\). Subtract the constant by zero signed mass and use
the wildcard bounds above. Each switched coordinate has coefficient
\(O(m^{-2})\), independent of its specified alternative. Its input
sum is over all hard alternatives, so subtraction from the total
reduces it to finitely many marginal and cell corrections. Multiplying
by \(d\) gives the displayed bound. On a hard pair only switched terms
remain, giving \(O((1+L)^6/m)\).
Consequently \(\sum w_a |G'_a(0)|^2=o(\mathcal D)\) by the preceding
weighted bounds and bounded \(e_a\). Removing the centre conditioning
gives \(\sum\mu_a^0 G'_a(0)=d\sum_a\mu_a\sum_b v_a(b)=0\).
Cauchy and the Hellinger bound for \(D_0\) now yield
\(\sum r_a^0G'_a(0)=o(\mathcal D)\).

\paragraph{Exceptional rows.}
Use actual singleton positions at \(z=1\), with nonnegative weights.
After prescribing them, drop the remaining all-hit and uniqueness
conditions while excluding the designated letters at other sites.
The placement bound \(P^r\) applies again. On a hard pair at most
\(Cm e_a\) marginals are below \(.9/m\). All other letters have
Poisson missing probability at most \(Cm^{-1.8}\). The exponential
moment of the two missing counts is thus at most
\((1+P)^{Cm e_a}(1+O((1+L)^{24}m^{-.8}))\)
by Cauchy, keeping the empty term equal to one. The outside factor
is \(1+O(1/m)\). The exceptional hard rows have total mass
\(O(mE)\), since \(e_a>c_*/m\) and \(r^0_a\le2r_a\). Their weighted
logarithms and derivative corrections cost
\(O(mE\log(2+L))=o(\mathcal D)\).

Exceptional soft rows require \(D_0\ge c_\theta L/m\). Designate
two missing colours per soft coordinate by a union bound and include
all switching singletons. Now \(|S_1||S_2|\le2r\). The soft marginal
bounds give an avoidance factor at most
\[
 (Cm^{-2+6\gamma})^r
 \prod_{t\in S_1}m^{2m r_{(t,*)}}
 \prod_{u\in S_2}m^{2m r_{(*,u)}} .
\]
Each sum of mixed masses is at most \((1/2+\gamma)/m\) by the one-copy
wildcard frequency. By convexity the corresponding sum of powers is
at most \(Cm^{1+2\gamma}\). Thus each additional letter costs at most
\(CPm^{-1+8\gamma}=o(1)\). With \(2s\) mandatory letters and the outside
factor \(O(m^{2s})\), the logarithm is bounded above by
\(32\gamma L+O(\log(2+L))\). The total soft mass is \(O(1/m)\) and
the derivative is bounded. Choose \(\theta\) first, then \(\gamma\)
small enough that this costs at most \(D_0/8+o(\mathcal D)\), then
\(\kappa,\eta,c_*\) as required above. Using
\(\log G_a(1)\le G_a(1)-1\) on the regular rows and adding the
derivative and exception bounds proves Warning~II (8).

\subsection*{6. Conclusion}\label{aux3-local-expansion-and-conclusion}

Substitute (8) into (7). Shrink \(\eta\) so \(C\eta\le1/8\) in (7). Then \(0\le-3D_0/4-c_\kappa dE+o(\mathcal D)\) forces \(D_0=E=0\). By (3), \(D_1=0\) as well. Hence \(r=\mu\) and \(H=H^\circ\). As observed at the start of §3, feasibility for the original coupling now forces \(\nu=\pi^{\otimes2}\). This proves (1). \(\square\)

\textbf{Formal statements.} The \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/regular/attachments/CAPPED-CRITERION.md}{capped} and \href{https://github.com/ChanTinPing/QRS/blob/8c508c798a4e56b6287da8539c1ddadb9ec8daf4/papers/regular/attachments/POINTWISE.md}{pointwise} criteria are intermediate implications. The main theorem and its separate formal proof are described in §4 of the main text.

\subsubsection*{Consequence with Warning I}\label{aux3-consequence-with-warning-i}

For each sufficiently large fixed \(k\) and integer \(d=(2k-1)\log k-1+O((\log k)/k)\), solve Warning I (1) in \([.4/(k-1),.6/(k-1)]\) and evaluate \(\Sigma\) in (2) there. In the uniform simple regular model, through all \(dn\) even, \(\Sigma>0\) gives \(k\)-colourability whp and \(\Sigma<0\) excludes it whp. Equality is impossible by the finite-difference argument of Warning I. The derivative estimate in §2 of the main text proves uniqueness in the indicated interval. See the \hyperref[the-limiting-integer-rule]{main theorem} for the extension to all sufficiently large fixed degrees. No simultaneous growth of \(k\) and \(n\) is asserted.


\addcontentsline{toc}{section}{References}
\begingroup\small
\begin{thebibliography}{99}
\bibitem{RGAM}
D. Achlioptas and C. Moore,
\href{https://arxiv.org/abs/cond-mat/0407278}{The chromatic number of random regular graphs},
APPROX/RANDOM, LNCS \textbf{3122} (2004), 219--228.

\bibitem{RGKPW}
G. Kemkes, X. P\'erez-Gim\'enez and N. Wormald,
\href{https://arxiv.org/abs/0812.2937}{On the chromatic number of random \(d\)-regular graphs},
\emph{Adv. Math.} \textbf{223} (2010), 300--328.

\bibitem{RGCEH}
A. Coja-Oghlan, C. Efthymiou and S. Hetterich,
\href{https://arxiv.org/abs/1308.4287}{On the chromatic number of random regular graphs},
\emph{J. Combin. Theory Ser. B} \textbf{116} (2016), 367--439.

\bibitem{RGKrz}
F. Krzakala, A. Pagnani and M. Weigt,
\href{https://arxiv.org/abs/cond-mat/0403725}{Threshold values, stability analysis, and high-\(q\) asymptotics for the coloring problem on random graphs},
\emph{Phys. Rev. E} \textbf{70} (2004), 046705.

\bibitem{RGZK}
L. Zdeborov\'a and F. Krzakala,
\href{https://arxiv.org/abs/0704.1269}{Phase transitions in the coloring of random graphs},
\emph{Phys. Rev. E} \textbf{76} (2007), 031131.

\bibitem{RGACG}
P. Ayre, A. Coja-Oghlan and C. Greenhill,
\href{https://arxiv.org/abs/1812.09691}{Lower bounds on the chromatic number of random graphs},
\emph{Combinatorica} \textbf{42} (2022), 617--658.

\bibitem{RGCO}
A. Coja-Oghlan,
\href{https://arxiv.org/abs/1305.0177}{Upper-bounding the \(k\)-colorability threshold by counting covers},
\emph{Electron. J. Combin.} \textbf{20}(3) (2013), P32.

\bibitem{RGSSZ}
A. Sly, N. Sun and Y. Zhang,
\href{https://arxiv.org/abs/1604.08546}{The number of solutions for random regular NAE-SAT},
\emph{Probab. Theory Related Fields} \textbf{182} (2022),
\href{https://doi.org/10.1007/s00440-021-01029-5}{doi:10.1007/s00440-021-01029-5}.

\bibitem{RGNSS}
D. Nam, A. Sly and Y. Sohn,
\href{https://arxiv.org/abs/2112.00152}{One-step replica symmetry breaking of random regular NAE-SAT II},
\emph{Comm. Math. Phys.} \textbf{405} (2024), article 61.

\bibitem{RGRW}
R. W. Robinson and N. C. Wormald,
\href{https://doi.org/10.1002/rsa.3240030202}{Almost all cubic graphs are Hamiltonian},
\emph{Random Structures Algorithms} \textbf{3} (1992), 117--125.

\bibitem{RGJ}
S. Janson,
\href{https://doi.org/10.1017/S0963548300001735}{Random regular graphs: asymptotic distributions and contiguity},
\emph{Combin. Probab. Comput.} \textbf{4} (1995), 369--405.
\end{thebibliography}
\endgroup
\end{document}